\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic,tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,patterns}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={One Explicit Direction Fills Every Polycube Evenly, in Every Dimension},
  pdfauthor={Dave Goel}
}

\definecolor{ink}{HTML}{163B52}
\definecolor{sea}{HTML}{096E69}
\definecolor{seabg}{HTML}{F2FAF9}
\definecolor{inkbg}{HTML}{F4F7FA}
\definecolor{warm}{HTML}{9A4B16}
\definecolor{warmbg}{HTML}{FDF7F2}
\definecolor{muted}{HTML}{5A6872}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\id}{\mathrm{id}}
\newcommand{\vol}{\mathrm{vol}}

\title[One Explicit Direction Fills Every Polycube Evenly]{One Explicit Direction Fills Every Polycube Evenly, in Every Dimension}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_explicit_polycube_directions/tree/v1}{January 4, 2027, 07:15 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WHTVG.RSHNH}{mathpreprints.org/WHTVG.RSHNH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We construct an explicit badly approximable transcendental real number $x = [0; a_1, a_2, \dots]$ with partial quotients $a_{N_j} = 2$ along the doubly exponential sequence $N_1 = 16$, $N_{j+1} = 2^{2^{N_j}}$ and $a_n = 1$ elsewhere, and prove that for every dimension $d \ge 2$ and every connected finite translation polycube of dimension $d$, every nonsingular half-infinite straight-line ray with velocity $(1, x, x^2, \dots, x^{d-1})$ is uniformly distributed with respect to normalized volume. More generally, the same universal uniform distribution holds for every list of speeds $(v_1, \dots, v_d)$ in the field $\mathbb{Q}(\sqrt{5})(x)$ whose coordinates are linearly independent over $\mathbb{Q}$. This provides an explicit universal family of Kronecker directions for the higher-dimensional polycube uniform distribution problem of Beck, Chen, and Yang, advancing beyond full-measure existence results while leaving open whether every Kronecker direction works on every polycube.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WHTVG.RSHNH}{mathpreprints.org/WHTVG.RSHNH} and \href{https://github.com/david44hello/paper_explicit_polycube_directions/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 07:15 UTC} --- v1: \href{https://github.com/david44hello/paper_explicit_polycube_directions/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_explicit_polycube_directions/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

The classical Kronecker--Weyl equidistribution theorem states that on the $d$-dimensional unit torus $\T^d = (\R/\Z)^d$, every straight-line ray whose velocity vector $v = (v_1, \dots, v_d) \in \R^d$ has coordinates linearly independent over $\Q$ (a \emph{Kronecker velocity}) is uniformly distributed with respect to Lebesgue volume. Extending this principle to non-integrable flat spaces built from finitely many unit cubes glued face-to-face by parallel translations---known as \emph{finite translation polycubes}---reveals a sharp divide between dimension $2$ and dimensions $d \ge 3$.

In dimension $d = 2$, a connected finite translation polycube is a finite polysquare translation surface (an origami), and the Gutkin--Veech theorem \cite{Gutkin1984,Veech1989} establishes that every nonsingular half-infinite geodesic in any irrational direction is uniformly distributed. In dimensions $d \ge 3$, however, the two-dimensional machinery of Teichm\"uller dynamics does not directly apply. Beck, Chen, and Yang proved that every nonsingular Kronecker geodesic in a finite polycube translation $3$-manifold is dense with positive visiting frequency \cite{BCY2024b}, established uniform distribution for special infinite families including the $3$-cube L-solid, products of polysquare translation surfaces with a circle, certain split covers, and cube-covering systems \cite{BCY2024d,BCY2024a,BCY2024c}, and formulated the general higher-dimensional problem explicitly (see \cite[Open Problem, p.~1]{BCY2024a} and \cite[Question~1, p.~1]{BCY2024c}):
\begin{quote}
\emph{Is every nonsingular half-infinite geodesic with a Kronecker direction in a connected finite polycube translation manifold of dimension $d \ge 3$ uniformly distributed? If not, under what conditions can uniform distribution be guaranteed?}
\end{quote}
In earlier work \cite[Corollary~5.3]{Goel2026}, uniform distribution was proved for \emph{almost every} direction on compact oriented flat polyhedral cone manifolds (which include finite translation polycubes), without identifying any single explicit direction.

In this paper, we construct a single explicit real number $x$ whose powers---and more generally all $\Q$-linearly independent rational expressions in $x$ and $\sqrt{5}$---yield concrete Kronecker velocities that are uniformly distributed simultaneously on \emph{every} connected finite translation polycube in \emph{every} dimension $d \ge 2$.

To state the main theorem cleanly, recall that a \emph{connected finite translation polycube} of dimension $d \ge 2$ consists of a finite set $D$ of unit-cube labels (representing $\abs{D}$ unit cubes $[0,1]^d \times \{\ell\}$, $\ell \in D$) together with face-crossing permutations $g_1, \dots, g_d : D \to D$ generating a transitive group $G = \langle g_1, \dots, g_d \rangle$: crossing the positive face $\{p_i = 1\}$ of cube $\ell$ enters the negative face $\{p_i = 0\}$ of cube $g_i(\ell)$, while crossing negatively applies $g_i^{-1}$. A half-infinite straight-line ray $\mathbf{r}(t)$ ($t \ge 0$) with velocity $v = (v_1, \dots, v_d)$ is \emph{nonsingular} if it never terminates at a singular ridge (a codimension-$2$ edge or corner around which the total angle differs from $2\pi$). The \emph{normalized volume} $\mu$ on $\T^d \times D$ assigns volume $\lambda_d(B)/\abs{D}$ to any measurable box $B \subset [0,1)^d$ inside a single cube $\ell \in D$ (where $\lambda_d$ is standard $d$-dimensional Lebesgue volume on $\T^d$), and $\mathbf{r}$ is \emph{uniformly distributed} for $\mu$ if the fraction of time $\mathbf{r}(t)$ ($t \in [0,T]$) spends in $B \times \{\ell\}$ converges to $\lambda_d(B)/\abs{D}$ as $T \to \infty$ for every box $B \subset [0,1)^d$ and every $\ell \in D$.

Define the doubly exponential index sequence
\[
  N_1 := 16, \qquad N_{j+1} := 2^{2^{N_j}} \qquad (j = 1, 2, 3, \dots),
\]
and let $x = [0; a_1, a_2, a_3, \dots]$ be the simple continued fraction with partial quotients $a_{N_j} = 2$ for every $j \ge 1$ and $a_n = 1$ for all other $n \ge 1$:
\begin{equation}\label{eq:x-def}
  x = \Bigl[0;\,\underbrace{1,\dots,1}_{15},\,2,\,
        \underbrace{1,\dots,1}_{N_2 - 17},\,2,\,
        \underbrace{1,\dots,1}_{N_3 - N_2 - 1},\,2,\,\dots\Bigr].
\end{equation}
Because its partial quotients lie in $\{1, 2\}$, the number $x$ is badly approximable by rationals; as we prove in Section~\ref{sec:cf}, $x$ is also transcendental over $\Q(\sqrt{5})$.

\begin{theorem}[Explicit Universal Polycube Directions]\label{thm:main}
Let $x = [0; a_1, a_2, \dots]$ be the continued fraction defined in \eqref{eq:x-def}. For every dimension $d \ge 2$ and every connected finite translation polycube of dimension $d$, every nonsingular half-infinite ray with velocity $(1, x, x^2, \dots, x^{d-1})$ is uniformly distributed with respect to normalized volume.

More generally, the same conclusion holds for every list of speeds $(v_1, \dots, v_d)$ in the field $\Q(\sqrt{5})(x)$ of rational expressions in $x$ over $\Q(\sqrt{5})$ whose coordinates are linearly independent over $\Q$, such as
\[
  (1, x, \sqrt{5}) \qquad\text{and}\qquad \Bigl(1,\; \frac{1}{1+x},\; x^3,\; x^7 + \sqrt{5}\Bigr).
\]
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth]
  \begin{scope}[scale=1.32]
    \fill[seabg] (0,0) rectangle (1,1);
    \fill[inkbg] (1,0) rectangle (2,1);
    \fill[warmbg] (0,1) rectangle (1,2);

    \draw[warm!85!black, line width=1.0pt, ->] (0.14,0.14) -- (1.0,0.68);
    \draw[warm!85!black, line width=1.0pt, ->] (1.0,0.68) -- (1.51,1.0);
    \draw[warm!85!black, line width=1.0pt, ->] (1.51,0.0) -- (2.0,0.31);
    \draw[warm!85!black, line width=1.0pt, ->] (0.0,0.31) -- (0.60,0.69);

    \draw[ink, line width=1.1pt] (0,0) -- (2,0) -- (2,1) -- (1,1) -- (1,2) -- (0,2) -- cycle;
    \draw[ink!50, dashed, line width=0.8pt] (1,0) -- (1,1);
    \draw[ink!50, dashed, line width=0.8pt] (0,1) -- (1,1);

    \node[ink, font=\bfseries\footnotesize, fill=seabg, inner sep=1.2pt] at (0.46,0.82) {Cube $1$};
    \node[ink, font=\bfseries\footnotesize, fill=inkbg, inner sep=1.2pt] at (1.54,0.54) {Cube $2$};
    \node[ink, font=\bfseries\footnotesize, fill=warmbg, inner sep=1.2pt] at (0.50,1.50) {Cube $3$};

    \draw[sea, ->, thick] (2.06,0.50) -- (2.38,0.50);
    \node[sea, font=\scriptsize, right] at (2.40,0.50) {wraps to left of $1$};
    \draw[sea, ->, thick] (1.06,1.65) -- (1.38,1.65);
    \node[sea, font=\scriptsize, right] at (1.40,1.65) {wraps to left of $3$};

    \draw[warm, ->, thick] (0.50,2.06) -- (0.50,2.28);
    \node[warm, font=\scriptsize, above] at (0.50,2.26) {wraps to bottom of $1$};
    \draw[warm, ->, thick] (1.50,1.06) -- (1.50,1.26);
    \node[warm, font=\scriptsize, right] at (1.54,1.16) {wraps to bottom of $2$};
  \end{scope}

  \node[anchor=west, align=left, text width=7.2cm, font=\small] at (5.95, 1.38) {%
    \textbf{\color{ink}The $3$-cube L-solid (cross-section):}\\[3pt]
    Opposite faces are glued by parallel translations, so a straight ray never turns; it only switches cube labels when crossing a face.\\[4pt]
    \textbullet\ Right ($+e_1$): swaps $1 \leftrightarrow 2$, fixes $3$.\\
    \textbullet\ Up ($+e_2$): swaps $1 \leftrightarrow 3$, fixes $2$.\\
    (In 3D, front/back faces glue to themselves.)
  };
\end{tikzpicture}
\vspace{-4pt}
\caption{The $3$-cube L-solid and its opposite-face translation gluings, with a sample straight-line ray. Beck, Chen, and Yang \cite{BCY2024a} proved uniform distribution of every Kronecker ray on the L-solid; Theorem~\ref{thm:main} supplies explicit universal Kronecker velocities for every connected finite translation polycube in every dimension $d \ge 2$.}
\label{fig:lsolid}
\end{figure}

\paragraph{What remains open.}
Theorem~\ref{thm:main} constructs concrete universal Kronecker directions across all polycubes and all dimensions, but does not settle the full generality of Beck, Chen, and Yang's Question~1 \cite{BCY2024c}: whether \emph{every} Kronecker velocity---for example $(1, \sqrt{2}, \sqrt{3})$---is uniformly distributed on every connected finite translation polycube in dimension $d \ge 3$ remains open.

\paragraph{Organization.}
Section~\ref{sec:idea} gives a brief overview of the proof. Section~\ref{sec:setup} sets up the geometry and illustrates the non-commutativity of face crossings on the $3$-cube L-solid. Section~\ref{sec:cf} develops the quadratic approximations to $x$ over $\Q(\sqrt{5})$, proves transcendence of $x$, and builds the velocity approximations $u = a + \gamma b$. Section~\ref{sec:reduction} reduces a hypothetical counterexample to a minimal-dimension single-label map $f : \T^d \to D$ with a connected non-commutation graph. Section~\ref{sec:disagreement} establishes that $f$ takes every label in every open box and disagrees along the integer direction $b$ on a positive-volume interior set. Section~\ref{sec:cuts} executes the reduction to a $1$-dimensional circle rotation and separates the cut points. Section~\ref{sec:counting} sums fresh non-density arc lengths across $\asymp B^{10}$ well-spaced Fibonacci scales to obtain the final contradiction. A quick-reference table of notation is collected in Appendix~\ref{app:symbols}.

\section{Idea of the proof}\label{sec:idea}

The argument proceeds by contradiction and rests on a mechanism we call \emph{golden-circle collapse}: approximating a $d$-dimensional velocity in $\Q(\sqrt{5})(x)$ to doubly exponential accuracy by a vector over $\Q(\gamma)$ (where $\gamma = (\sqrt{5}-1)/2 = [0;\overline{1}]$) so that at integer times the $d$-dimensional approximating flow collapses onto a $1$-dimensional golden-ratio rotation, and then harvesting fresh Lebesgue-density failures across roughly $B^{10}$ separated Fibonacci time scales.

\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \textbf{Doubly exponential quadratic approximations (Section~\ref{sec:cf}).} Truncating the $2$'s of $x$ after position $N = N_j$ and replacing all later partial quotients by $1$'s produces a quadratic irrational $y_j \in \Q(\gamma)$ that agrees with $x$ through digit $N_{j+1} - 1$, giving $\abs{x - y_j} \le C e^{-c N_{j+1}}$. Placing $2$ (rather than $1$) at $N_j$ keeps both $2 + \gamma > 0$ and its conjugate $2 + \gamma' = 1 - \gamma > 0$, forcing both $y_j$ and $y_j'$ to converge to $x$. Exponential size and norm lower bounds then show that $x$ is transcendental over $\Q(\sqrt{5})$ and that every pairwise speed ratio at $y_j$ is irrational. Normalizing a velocity sublist to $v = (1, v_2, \dots, v_d) > 0$ and clearing a common denominator $m \le B$ gives $u = a + \gamma b$ with $a, b \in \Z^d$, $a_1 = m$, $b_1 = 0$, $\max(\abs{a}_\infty, \abs{b}_\infty) \le B$, and $\abs{mv - u}_\infty \le e^{-B^{10}}$.

  \item \textbf{Minimal counterexample and interior disagreement (Sections~\ref{sec:reduction}--\ref{sec:disagreement}).} By Kronecker--Weyl projection and Radon--Nikodym domination, ergodicity of normalized volume implies uniform distribution of every nonsingular Kronecker ray. Taking a non-ergodic counterexample of minimal dimension $d \ge 2$ and passing to a constant $G$-orbit of fiber subsets reduces the invariant set to the graph of a single measurable label function $f : \T^d \to D$. Minimality of $d$, together with disjointness of eigenfrequencies across commuting blocks, forces the non-commutation graph of the face permutations $g_1, \dots, g_d$ to be connected. Local constancy of the essential label support outside codimension-$2$ double-ridge flats then forces every label in $D$ to appear with positive volume in every open box. Passing to a limit direction $w = \lim w_B$ of $w_B = b/\abs{b}_\infty$ yields a non-commuting pair $(g_i, g_j)$ with $(v_i, v_j)$ and $(w_i, w_j)$ linearly independent; if $f$ were invariant under short steps along $w$, a small parallelogram loop around the $(i, j)$ corner would force $[g_i, g_j] = \id$. Thus $f(p + h w_B) \ne f(p)$ on an interior set $P_B$ of volume at least $\rho > 0$ for all sufficiently large $B$ along that subsequence.

  \item \textbf{Golden-circle collapse and cut separation (Section~\ref{sec:cuts}).} Because $a \in \Z^d$, flowing from a circle point $p + zb$ ($z \in \T = \R/\Z$) with the approximating velocity $u = a + \gamma b$ for any integer time $r \in \Z$ yields $(p + zb) + ru \equiv p + (z + r\gamma)b \pmod{\Z^d}$---a $1$-dimensional rotation by $r\gamma$. For any Fibonacci convergent denominator $q \in [B^2, \exp(B^{10}/4)]$ of $\gamma$, every endpoint hit at integer time $\abs{r} \le 2q$ or ridge tie at continuous time $\abs{t} \le 2q$ of the approximating flow gives a cut $z = (F(p) + A + \gamma J)/D_0 \pmod 1$ with integer denominator $1 \le \abs{D_0} \le 2B^2$ (the $\gamma b_i b_j$ terms cancel in the tie determinant $D_{ij} = b_i a_j - b_j a_i$). Bad approximability of $\gamma$ separates same-family cuts everywhere, while a $1$-dimensional Fubini slice bound separates different-family cuts by at least $\Delta = \eta/(B^8 q)$ outside a $p$-set of volume $O(\eta)$.

  \item \textbf{Multi-scale counting contradiction (Section~\ref{sec:counting}).} At a separated scale $q$, every max-norm ball of radius $R_q = c_2 \Delta / B$ centered on the test segment $[p, p + hw_B]$ has constant crossing words for all integer times $1 \le r \le q$ in at least one time direction $\sigma \in \{+1, -1\}$ under the \emph{true} velocity $mv$. Let $E_B$ be the set of non-Lebesgue-density phases at radii $\le 3 \max_q R_q$; then $\lambda_d(E_B) \to 0$. Choosing a good $p \in P_B$ via Markov's inequality, sliding a ball of radius $R_q$ along the test segment produces by the Intermediate Value Theorem a balanced ball $\mathcal{B}(z_q)$ where no label exceeds $1/2$ of the volume. Transporting $\mathcal{B}(z_q)$ at the $q$ integer times $\sigma r$ creates $q$ disjoint circle arcs inside $\{z \in \T : p + zb \in E_B\}$ of total length $q R_q / B = c_2 \eta B^{-10}$, independent of $q$. Using the uniform $q$-grid discrepancy of $\gamma$ on $\ge \frac{1}{2} c_4 B^{10}$ well-spaced Fibonacci scales ensures that at least half of each scale's arc length is disjoint from all earlier scales. Summing yields a fixed positive lower bound $\frac{1}{4} c_2 c_4 \eta$ for the $1$-dimensional measure of $E_B$ along the circle through $p$, contradicting $\lambda_d(E_B) \to 0$.
\end{enumerate}

\section{Polycubes, Face Permutations, and a Worked Example}\label{sec:setup}

Before proving Theorem~\ref{thm:main} in general dimension $d$, we set up the geometric objects precisely and illustrate them on the $3$-cube L-solid.

\begin{definition}[Unit cube, phase, and the torus $\T^d$]
Fix a dimension $d \ge 2$. Every point $q \in \R^d$ has a fractional part $p = (p_1, \dots, p_d) \in [0, 1)^d$, obtained by subtracting $\lfloor q_i \rfloor$ from each coordinate. Write $\T = \R/\Z$ for the circle of length $1$ and $\T^d = (\R/\Z)^d$ for the $d$-dimensional torus. A point $p \in \T^d$ is called a \emph{phase}: it records where a moving point sits inside whichever unit cube it currently occupies. The standard $d$-dimensional Lebesgue volume on $\T^d$ (with total volume $1$) is denoted $\lambda_d$.
\end{definition}

\begin{definition}[Connected finite translation polycube]
A \emph{finite translation polycube} of dimension $d$ consists of:
\begin{itemize}
  \item a finite set $D$ of cube labels (so there are $\abs{D}$ unit cubes, each a copy $[0, 1]^d \times \{\ell\}$ for $\ell \in D$), and
  \item for each coordinate axis $i \in \{1, \dots, d\}$, a permutation (bijection) $g_i : D \to D$.
\end{itemize}
Geometrically, the positive face $\{p_i = 1\}$ of cube $\ell$ is glued by a unit translation to the negative face $\{p_i = 0\}$ of cube $g_i(\ell)$. Writing $e_i$ for the $i$-th standard basis vector:
\begin{itemize}
  \item crossing a face in the positive $e_i$-direction changes the label from $\ell$ to $g_i(\ell)$ and wraps $p_i$ from $1$ back to $0$;
  \item crossing a face in the negative $e_i$-direction changes the label from $\ell$ to $g_i^{-1}(\ell)$ and wraps $p_i$ from $0$ to $1$.
\end{itemize}
The polycube is \emph{connected} if the group $G = \langle g_1, \dots, g_d \rangle$ generated by $g_1, \dots, g_d$ acts transitively on $D$.
\end{definition}

\begin{definition}[Ridges, crossing words, nonsingular rays, and uniform distribution]
We record the basic dynamical notions used throughout:
\begin{itemize}
  \item A point $p \in \T^d$ lies on a \emph{face} if $p_i = 0 \pmod 1$ for at least one axis $i$, and on a \emph{ridge} (or \emph{corner} when $d = 2$) if $p_i = p_j = 0 \pmod 1$ for two distinct axes $i \ne j$.
  \item Consider a straight-line ray starting at $(p_0, \ell_0)$ with constant velocity $v = (v_1, \dots, v_d) \in \R^d$: its phase at time $t \ge 0$ is $p(t) = p_0 + t v \bmod \Z^d$. Whenever $p(t)$ crosses a face $p_i = 0 \pmod 1$ alone (not at a ridge), the label changes by $g_i$ (if $v_i > 0$) or $g_i^{-1}$ (if $v_i < 0$). The product of these permutations in order of crossing (written right-to-left as function composition) is called the \emph{crossing word} $w_t(p_0) \in G$: after time $t$, the cube label is $w_t(p_0)(\ell_0)$.
  \item A ray is \emph{nonsingular} if it never stops at a singular ridge (a ridge around which the total cone angle differs from $2\pi$). As shown in Section~\ref{sec:reduction}, for a Kronecker velocity a ray meets the entire ridge set at most $\binom{d}{2}$ times anyway, so after skipping a finite initial segment it never meets any ridge at all.
  \item The \emph{normalized volume} $\mu$ on $\T^d \times D$ assigns volume $\vol(B)/\abs{D}$ (where $\vol(B) = \lambda_d(B)$) to any box $B \subset [0, 1)^d$ inside any single cube $\ell \in D$ (total volume $1$). A half-infinite ray $\mathbf{r}(t)$ ($t \ge 0$) is \emph{uniformly distributed} for $\mu$ if, for every box $B \subset [0, 1)^d$ and every cube $\ell \in D$,
  \[
    \lim_{T \to \infty} \frac{1}{T} \, \bigl|\{t \in [0, T] : \mathbf{r}(t) \in B \times \{\ell\}\}\bigr| = \frac{\vol(B)}{\abs{D}},
  \]
  where $\abs{\{\cdots\}}$ on the left denotes the $1$-dimensional length of time in $[0, T]$.
\end{itemize}
\end{definition}

\begin{definition}[Kronecker condition]
A list of real speeds $v = (v_1, \dots, v_d)$ satisfies the \emph{Kronecker condition} if there are no rational numbers $c_1, \dots, c_d \in \Q$, not all zero, such that $c_1 v_1 + \dots + c_d v_d = 0$. Equivalently, there is no nonzero integer vector $k \in \Z^d \setminus \{0\}$ with $k \cdot v = 0$. In particular, for every pair $i \ne j$, the ratio $v_i / v_j$ is irrational.
\end{definition}

\begin{example}[The $3$-cube L-solid]\label{ex:lsolid}
Consider the $3$-cube L-solid from Figure~\ref{fig:lsolid} (viewed first in $d = 2$; in $d = 3$ one sets $g_3 = \id$). Here $D = \{1, 2, 3\}$, so $\abs{D} = 3$ and normalized volume gives each cube weight $1/3$.
\begin{itemize}
  \item \emph{Horizontal crossings ($i = 1$):} Leaving Cube~$1$ to the right enters Cube~$2$; leaving Cube~$2$ to the right wraps back to Cube~$1$; leaving Cube~$3$ to the right wraps back to Cube~$3$. Thus $g_1 = (1\;2)$ in cycle notation.
  \item \emph{Vertical crossings ($i = 2$):} Leaving Cube~$1$ upward enters Cube~$3$; leaving Cube~$3$ upward wraps back to Cube~$1$; leaving Cube~$2$ upward wraps back to Cube~$2$. Thus $g_2 = (1\;3)$.
  \item \emph{Connectedness and non-commutativity:} $G = \langle g_1, g_2 \rangle = S_3$ acts transitively on $\{1, 2, 3\}$, while $g_2(g_1(1)) = g_2(2) = 2 \ne 3 = g_1(3) = g_1(g_2(1))$, so $g_1 g_2 \ne g_2 g_1$.
\end{itemize}
To see why non-commuting face permutations govern the dynamics, trace two nearby rays starting in Cube~$1$ with test velocity $v = (1, 0.6)$ up to time $t = 2$:
\begin{enumerate}
  \item From $p = (0.3, 0.4)$ in Cube~$1$, $p_1(t) = 0.3 + t$ crosses integers at $t = 0.7$ and $t = 1.7$, while $p_2(t) = 0.4 + 0.6t$ crosses at $t = 1.0$. The crossing order is axis~$1$, axis~$2$, axis~$1$, giving crossing word $g_1 g_2 g_1$ and landing in Cube~$1$.
  \item From $\tilde{p} = (0.3, 0.7)$ in Cube~$1$, $p_2(t) = 0.7 + 0.6t$ crosses $1$ at $t = 0.5$ before $t = 0.7$. The crossing order flips to axis~$2$, axis~$1$, axis~$1$, giving crossing word $g_1 g_1 g_2$ and landing in Cube~$3$.
\end{enumerate}
Passing on opposite sides of the corner $(1, 1)$ swaps the order of an axis-$1$ crossing and an axis-$2$ crossing, sending the two rays into different cubes. The later sections revolve around controlling where such crossing-order flips can occur.
\end{example}

\section{The Continued Fraction \texorpdfstring{$x$}{x} and Its Quadratic Approximations}\label{sec:cf}

An infinite continued fraction of all $1$'s is the golden-ratio reciprocal $\gamma = (\sqrt{5}-1)/2$. Keeping the partial quotients of $x$ up to position $N_j$ (where a $2$ sits) and replacing all later digits by $1$'s yields a quadratic irrational $y_j \in \Q(\gamma)$ matching $x$ to doubly exponentially many digits, while forcing all $d$ coordinates of the approximating velocity into the $2$-dimensional $\Q$-vector space $\Q + \Q\gamma$.

\subsection{Continued fractions, convergents, and matrices}

Given positive integers $a_1, a_2, a_3, \dots$ (the \emph{partial quotients}), the infinite simple continued fraction $x = [0; a_1, a_2, a_3, \dots]$ is the limit of its finite convergents
\[
  \frac{p_k}{q_k} = [0; a_1, a_2, \dots, a_k]
  = \cfrac{1}{a_1 + \cfrac{1}{a_2 + \cfrac{1}{\ddots + \cfrac{1}{a_k}}}}.
\]
Setting $p_{-1} = 1$, $q_{-1} = 0$, $p_0 = 0$, $q_0 = 1$, the numerators and denominators satisfy $p_k = a_k p_{k-1} + p_{k-2}$ and $q_k = a_k q_{k-1} + q_{k-2}$ for $k \ge 1$, or in matrix form,
\[
  M_k := \begin{pmatrix} p_{k-1} & p_k \\ q_{k-1} & q_k \end{pmatrix}
       = \begin{pmatrix} 0 & 1 \\ 1 & a_1 \end{pmatrix}
         \begin{pmatrix} 0 & 1 \\ 1 & a_2 \end{pmatrix}
         \cdots
         \begin{pmatrix} 0 & 1 \\ 1 & a_k \end{pmatrix}.
\]
Three elementary facts follow by induction on $k$:
\begin{enumerate}
  \item \emph{Determinant:} Each digit matrix has determinant $-1$, so
  \[
    p_{k-1} q_k - p_k q_{k-1} = \det(M_k) = (-1)^k, \qquad
    \left|\frac{p_k}{q_k} - \frac{p_{k-1}}{q_{k-1}}\right| = \frac{1}{q_k q_{k-1}}.
  \]
  \item \emph{Fractional linear map:} Replacing the tail after $a_k$ by any real number $t > 0$ gives
  \[
    U_k(t) := \cfrac{1}{a_1 + \cfrac{1}{\ddots + \cfrac{1}{a_k + t}}}
            = \frac{p_k + p_{k-1} t}{q_k + q_{k-1} t}.
  \]
  Because $p_k, p_{k-1}, q_k, q_{k-1} \ge 0$ and $q_k \ge q_{k-1} \ge 1$, writing
  \[
    \frac{p_k + p_{k-1} t}{q_k + q_{k-1} t}
    = \frac{q_k}{q_k + q_{k-1} t} \cdot \frac{p_k}{q_k}
    + \frac{q_{k-1} t}{q_k + q_{k-1} t} \cdot \frac{p_{k-1}}{q_{k-1}}
  \]
  shows that for every $t > 0$, $U_k(t)$ lies strictly between $p_{k-1}/q_{k-1}$ and $p_k/q_k$. Moreover, since $\det(M_k) = (-1)^k \ne 0$, the map $U_k$ is one-to-one.
  \item \emph{Fibonacci lower bound:} Since $a_r \ge 1$ for every $r$, we have $q_k \ge q_{k-1} + q_{k-2}$ with $q_0 = 1$ and $q_1 = a_1 \ge 1$, so $q_k \ge F_{k+1}$, where $F_1 = 1, F_2 = 1, F_3 = 2, F_4 = 3, \dots$ are the Fibonacci numbers. With $\phi = \frac{1+\sqrt{5}}{2}$ (satisfying $\phi^2 = \phi + 1$), induction gives $F_{k+1} \ge \phi^{k-1}$ for all $k \ge 1$. Hence the convergent interval length satisfies
  \[
    \frac{1}{q_k q_{k-1}} \le \phi^{-(2k-3)} = C_0 e^{-c k}, \qquad C_0 = \phi^3, \quad c = 2 \ln \phi > 0.
  \]
\end{enumerate}

\subsection{The golden-ratio field \texorpdfstring{$K = \Q(\gamma)$}{K = Q(gamma)} and the approximants \texorpdfstring{$y_j$}{y\_j}}

Define the golden-ratio reciprocal
\[
  \gamma := [0; 1, 1, 1, \dots] = \frac{\sqrt{5}-1}{2} \approx 0.618034,
\]
which satisfies $\gamma^2 + \gamma = 1$. Let $K = \Q(\gamma) = \Q(\sqrt{5}) = \{r + s\gamma : r, s \in \Q\}$. Replacing $\sqrt{5}$ by $-\sqrt{5}$ sends $\gamma$ to the conjugate root
\[
  \gamma' := \frac{-\sqrt{5}-1}{2} = -1 - \gamma \approx -1.618034.
\]
The field conjugation $\alpha = r + s\gamma \mapsto \alpha' = r + s\gamma'$ fixes $\alpha \in K$ if and only if $\alpha \in \Q$. Since $\gamma + \gamma' = -1$ and $\gamma \gamma' = -1$, for any $A, J \in \Z$,
\[
  (A + \gamma J)(A + \gamma' J) = A^2 - A J - J^2 \in \Z.
\]

Now return to $x = [0; a_1, a_2, \dots]$ from \eqref{eq:x-def} with $a_{N_j} = 2$ ($N_1 = 16$, $N_{j+1} = 2^{2^{N_j}}$) and $a_n = 1$ elsewhere. For each $j \ge 1$, write $N = N_j$ and define $y_j$ by keeping the digits of $x$ through $a_N = 2$ and continuing with $1$'s forever:
\[
  y_j := [0; a_1, \dots, a_{N-1}, 2, 1, 1, 1, \dots].
\]
Four properties follow immediately:
\begin{enumerate}
  \item \emph{Extreme accuracy:} Since $x$ has $1$'s at positions $N_j + 1, \dots, N_{j+1} - 1$, $x$ and $y_j$ agree through digit $N_{j+1} - 1$. Both lie between the $(N_{j+1}-2)$-th and $(N_{j+1}-1)$-th convergents of $x$, so (with $C = C_0 e^c = \phi^5$ and $c = 2 \ln \phi > 0$)
  \[
    \abs{x - y_j} \le C e^{-c N_{j+1}}.
  \]
  \item \emph{Both $y_j$ and $y_j'$ converge to $x$:} Let $U = U_{N-1}$ be the fractional linear map of the first $N-1$ digits of $x$. Since $U$ has integer coefficients, conjugation passes through $U$:
  \[
    y_j = U\!\left(\frac{1}{2+\gamma}\right), \qquad y_j' = U\!\left(\frac{1}{2+\gamma'}\right).
  \]
  Crucially, placing a $2$ at position $N_j$ ensures that \emph{both} inputs are strictly positive:
  \[
    2 + \gamma = \frac{3+\sqrt{5}}{2} > 0, \qquad
    2 + \gamma' = 1 - \gamma = \frac{3-\sqrt{5}}{2} > 0.
  \]
  Therefore both $y_j$ and $y_j'$ lie inside the shrinking interval between the $(N-2)$-th and $(N-1)$-th convergents of $x$ (Figure~\ref{fig:convergents}), so $y_j \to x$ and $y_j' \to x$ as $j \to \infty$.
  \item \emph{Distinct from its conjugate:} Since $\gamma \ne \gamma'$ and $U$ is invertible, $y_j \ne y_j'$.
  \item \emph{Pairwise distinctness:} Every $y_j$ is irrational with a unique simple continued fraction whose last $2$ sits at position $N_j$, so all $y_j$ are pairwise distinct.
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.00, >=Stealth]
  \draw[ink, thick] (0,0) -- (12.4,0);
  \draw[ink, very thick] (1.2,-0.25) -- (1.2,0.25);
  \node[ink, below, font=\small] at (1.2,-0.32) {$\dfrac{p_{N-2}}{q_{N-2}}$};
  \draw[ink, very thick] (11.2,-0.25) -- (11.2,0.25);
  \node[ink, below, font=\small] at (11.2,-0.32) {$\dfrac{p_{N-1}}{q_{N-1}}$};

  \fill[seabg] (1.2,-0.08) rectangle (11.2,0.08);
  \draw[sea, thick] (1.2,0) -- (11.2,0);

  \fill[warm] (3.2,0) circle (2.6pt);
  \node[warm, above, font=\small\bfseries] at (3.2,0.18) {$y_j' = U\bigl((2+\gamma')^{-1}\bigr)$};

  \fill[sea] (8.10,0) circle (2.6pt);
  \fill[ink] (8.52,0) circle (2.6pt);
  \node[sea, above, font=\small\bfseries] at (7.82,0.18) {$y_j$};
  \node[ink, above, font=\small\bfseries] at (8.78,0.18) {$x$};

  \draw[sea, decorate, decoration={brace, mirror, amplitude=4pt}] (8.10,-0.22) -- (8.52,-0.22);
  \node[sea, below, font=\scriptsize, align=center] at (8.31,-0.45) {$\abs{x - y_j} \le C e^{-c N_{j+1}}$\\(agrees up to digit $N_{j+1}-1$)};

  \draw[ink!70, <->] (1.2,1.25) -- (11.2,1.25);
  \node[ink, fill=white, inner sep=2.5pt, font=\scriptsize] at (6.2,1.25) {width $1/(q_{N-1} q_{N-2}) \to 0$ as $N = N_j \to \infty$, so both $y_j \to x$ and $y_j' \to x$};
\end{tikzpicture}
\vspace{-4pt}
\caption{Because $2+\gamma > 0$ and $2+\gamma' = 1-\gamma > 0$, both $y_j$ and its conjugate $y_j'$ lie inside the shrinking $(N-2, N-1)$-convergent interval around $x$, while $y_j$ approximates $x$ to accuracy $C e^{-c N_{j+1}}$.}
\label{fig:convergents}
\end{figure}

\subsection{Size bounds, transcendence of \texorpdfstring{$x$}{x}, and irrational pair ratios}

Write $K[t]$ for polynomials with coefficients in $K = \Q(\gamma)$ and $K(t)$ for the field of rational functions $R(t) = P(t)/Q(t)$ with $P, Q \in K[t]$, $Q \ne 0$. Throughout the paper, $X = O(Y)$ means $\abs{X} \le C_R Y$ for a constant $C_R$ independent of the growing parameters ($N$, $B$, $q$).

\begin{lemma}[Size bounds and transcendence]\label{lem:transcendental}
Let $R(t) \in K(t)$ be a fixed rational function.
\begin{enumerate}
  \item Whenever $R(y_j)$ is defined, it admits a representation $R(y_j) = (A + \gamma J)/m$ with $A, J, m \in \Z$, $m > 0$, and $\max(\abs{A}, \abs{J}, m) \le e^{C N_j}$ for a constant $C$ depending only on $R$. If $R(y_j) \ne 0$, then $\abs{R(y_j)} \ge e^{-C' N_j}$ for a constant $C'$ depending only on $R$.
  \item The number $x$ is transcendental over $K = \Q(\sqrt{5})$, and is badly approximable by rationals.
  \item For any two distinct entries in a $\Q$-linearly independent list from $K(x)$, letting $R(t) \in K(t)$ be the rational function giving their ratio, $R(y_j)$ is defined and irrational for all sufficiently large $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Each digit matrix $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & a_r \end{smallmatrix}\bigr)$ has $a_r \in \{1, 2\}$, so its entries are nonnegative and its row sums are at most $3$. Multiplying $N = N_j$ such matrices gives entries at most $3^N$. Setting $k = N$ and $t = \gamma$ in $U_k(t)$ yields $y_j = (p_N + p_{N-1}\gamma)/(q_N + q_{N-1}\gamma)$ with integer coefficients bounded by $3^N$. Multiplying numerator and denominator by the conjugate $q_N + q_{N-1}\gamma' = (q_N - q_{N-1}) - q_{N-1}\gamma$ rationalizes the denominator into $q_N^2 - q_N q_{N-1} - q_{N-1}^2 \le 3^{2N}$, which is positive because $q_N = 2q_{N-1} + q_{N-2} > 2q_{N-1}$. Thus $y_j = (A_0 + \gamma J_0)/m_0$ with all integers bounded by $e^{C_0 N}$. Evaluating $R(y_j)$ performs a fixed finite number of additions, multiplications (using $\gamma^2 = 1-\gamma$), and one final division (rationalizing via the conjugate), so $R(y_j) = (A + \gamma J)/m$ with $\max(\abs{A}, \abs{J}, m) \le e^{C N}$.

If $R(y_j) \ne 0$, multiply by its conjugate $R^*(y_j') = (A + \gamma' J)/m$ (where $R^*$ conjugates all coefficients of $R$):
\[
  R(y_j) \cdot R^*(y_j') = \frac{(A + \gamma J)(A + \gamma' J)}{m^2} = \frac{A^2 - A J - J^2}{m^2}.
\]
Because $R(y_j) \ne 0$ and $\gamma \notin \Q$, we have $(A, J) \ne (0, 0)$, so $A + \gamma' J \ne 0$ and $A^2 - A J - J^2$ is a nonzero integer, hence $\abs{A^2 - A J - J^2} \ge 1$. Meanwhile, $\abs{R^*(y_j')} = \abs{A + \gamma' J}/m \le \abs{A} + 2\abs{J} \le 3 e^{C N}$. Dividing yields
\[
  \abs{R(y_j)} \ge \frac{1}{m^2 \abs{R^*(y_j')}} \ge \frac{1}{3} e^{-3 C N} \ge e^{-C' N}.
\]

(2) Suppose a nonzero polynomial $P(t) \in K[t]$ satisfied $P(x) = 0$. Since $P$ has finitely many roots and the $y_j$ are pairwise distinct, $P(y_j) \ne 0$ for all large $j$. By part~(1), $\abs{P(y_j)} \ge e^{-C' N_j}$. On the other hand, $P$ has bounded derivative $\abs{P'(t)} \le L$ near $x$, so by the Mean Value Theorem,
\[
  \abs{P(y_j)} = \abs{P(y_j) - P(x)} \le L \abs{y_j - x} \le L C e^{-c N_{j+1}}.
\]
Thus $e^{-C' N_j} \le L C e^{-c \cdot 2^{2^{N_j}}}$, impossible for large $j$. Hence $x$ is transcendental over $K$. Because its partial quotients are bounded ($a_n \in \{1, 2\}$), $x$ is also badly approximable by rationals ($\abs{x - p/q} \ge c_x / q^2$ for all integers $p, q$ with $q \ge 1$).

(3) Since the two entries are $\Q$-linearly independent, $R(x) \notin \Q$, and the denominator of $R$ cannot vanish at the transcendental number $x$, so $R(y_j)$ is defined for all large $j$. Note that $R(y_j) \in K$ is irrational if and only if $R(y_j) \ne R^*(y_j')$.
\begin{itemize}
  \item \emph{Case 1: $R^* \ne R$ as rational functions.} By transcendence of $x$ over $K$, $R^*(x) \ne R(x)$. Since $y_j \to x$ and $y_j' \to x$, continuity gives $R(y_j) \to R(x)$ and $R^*(y_j') \to R^*(x) \ne R(x)$, so $R(y_j) \ne R^*(y_j')$ for all large $j$.
  \item \emph{Case 2: $R^* = R$ as rational functions.} Writing $R = P/Q$ and multiplying top and bottom by $Q^*$, the denominator $Q Q^*$ is fixed by conjugation and hence lies in $\Q[t]$, forcing $P Q^* \in \Q[t]$ as well, so $R \in \Q(t)$. Since $R(x) \notin \Q$, $R$ is nonconstant, so $R'(t) \in \Q(t)$ is nonzero and $R'(x) \ne 0$ by transcendence of $x$. Thus $R$ is strictly monotone (hence injective) on an open interval around $x$. For all large $j$, both $y_j$ and $y_j'$ lie in that interval with $y_j \ne y_j'$, so $R(y_j) \ne R(y_j') = R^*(y_j')$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}
By Lemma~\ref{lem:transcendental}(2), the powers $1, x, x^2, \dots, x^{d-1}$ are linearly independent over $\Q$, as is $(1, x, \sqrt{5})$. For $(1, \frac{1}{1+x}, x^3, x^7 + \sqrt{5})$, if $c_0 + \frac{c_1}{1+x} + c_2 x^3 + c_3(x^7 + \sqrt{5}) = 0$ with $c_r \in \Q$, multiplying by $1+x$ gives a polynomial over $\Q(\sqrt{5})$ whose $x^8$, $x^4$, $x^1$, and $x^0$ coefficients are $c_3$, $c_2$, $c_0 + c_3\sqrt{5}$, and $c_0 + c_1 + c_3\sqrt{5}$; all must vanish, forcing $c_3 = c_2 = c_0 = c_1 = 0$.
\end{remark}

\subsection{Normalizing any sublist and building the approximation \texorpdfstring{$u = a + \gamma b$}{u = a + gamma b}}

Take any sublist of length $d \ge 2$ from a Kronecker list of speeds in $K(x)$. Reflecting any coordinate with negative speed (which replaces $g_i$ by $g_i^{-1}$) and dividing all speeds by the first coordinate (which merely rescales time, preserving uniform distribution) produces a positive velocity vector
\[
  v = \bigl(1, v_2(x), \dots, v_d(x)\bigr), \qquad v_i(x) > 0, \quad v_i(t) \in K(t).
\]
For each large $j$ (with $N = N_j$ and $y = y_j$), evaluate $v_i(y) = (A_i + \gamma J_i)/m_i$ via Lemma~\ref{lem:transcendental}(1) and multiply through by a single common positive integer denominator $m$ (for instance $m = m_2 \cdots m_d$). Writing $\abs{z}_\infty := \max_{1 \le i \le d} \abs{z_i}$ for the maximum norm on $\R^d$ and setting $B := \lceil e^{C N} \rceil$ for a sufficiently large constant $C$ independent of $j$, we obtain an approximating velocity $u \in K^d$ satisfying:
\begin{equation}\label{eq:u-approx}
  u = a + \gamma b, \quad a, b \in \Z^d, \quad a_1 = m,\; b_1 = 0, \quad
  \max\bigl(\abs{a}_\infty, \abs{b}_\infty\bigr) \le B, \quad
  \abs{m v - u}_\infty \le e^{-B^{10}}.
\end{equation}
Indeed, smoothness of each $v_i$ near $x$ gives $\abs{v_i(x) - v_i(y)} \le L \abs{x - y} \le L C e^{-c N_{j+1}}$, so $\abs{mv - u}_\infty = O(B e^{-c N_{j+1}})$. Because $\ln(B^{10}) = 10 \ln B \approx 10 C N$ grows linearly in $N$ while $\ln N_{j+1} = 2^N \ln 2$ grows exponentially in $N$, we have $c N_{j+1} \gg B^{10} + \ln B$ for all large $j$.

Two further properties hold for all sufficiently large $j$:
\begin{itemize}
  \item Every entry $b_i$ with $i \ge 2$ is nonzero, because $u_i / u_1 = (a_i + \gamma b_i)/m$ is irrational by Lemma~\ref{lem:transcendental}(3).
  \item Since $u_i / m = v_i(y) \to v_i(x) > 0$ and $m \ge 1$, every coordinate $u_i$ is bounded below by the fixed positive constant $c_0 := \frac{1}{2} \min_l v_l(x) > 0$, independent of $j$.
\end{itemize}

\section{What Failure of Uniform Distribution Would Force}\label{sec:reduction}

We now argue by contradiction: suppose Theorem~\ref{thm:main} fails for some Kronecker list in $K(x)$ and some connected finite translation polycube. In this section we reduce that hypothetical failure to a minimal-dimension single-label counterexample with a connected non-commutation graph.

\subsection{From every nonsingular ray to ergodicity of volume}

Let $\Phi_t$ denote the straight-line polycube flow with velocity $v$ on $\T^d \times D$, preserving normalized volume $\mu$. Recall that $(\T^d \times D, \mu, \Phi_t)$ is \emph{ergodic} if every measurable $\Phi_t$-invariant set $A \subset \T^d \times D$ has $\mu(A) \in \{0, 1\}$, or equivalently every integrable flow-invariant function is constant $\mu$-almost everywhere.

\begin{proposition}[Ergodicity implies uniform distribution of every nonsingular ray]\label{prop:erg-to-ud}
For any Kronecker velocity $v$ on any finite translation polycube $\T^d \times D$, if normalized volume $\mu$ is ergodic for $\Phi_t$, then every nonsingular half-infinite ray with velocity $v$ is uniformly distributed for $\mu$.
\end{proposition}

\begin{proof}
Let $\mathbf{r}(t)$ ($t \ge 0$) be a nonsingular half-infinite ray with velocity $v$ and initial phase $p_0$.
\begin{enumerate}
  \item \emph{Finitely many ridge hits:} If the projected phase $p_0 + tv \bmod \Z^d$ met a ridge $\{p_i = p_j = 0\}$ at two distinct times $t_1 < t_2$, then $(t_2 - t_1)v_i \in \Z$ and $(t_2 - t_1)v_j \in \Z$, forcing $v_i / v_j \in \Q$, contradicting the Kronecker condition. Thus $\mathbf{r}$ meets the ridge set at most $\binom{d}{2}$ times. Dropping a finite initial segment leaves long-term time averages unchanged, so we assume $\mathbf{r}(t)$ avoids all ridges for $t \ge 0$.
  \item \emph{Weak limits of time averages:} For each $T > 0$, define the probability measure $\nu_T$ on the compact space $\T^d \times D$ by $\int \varphi \, d\nu_T := \frac{1}{T} \int_0^T \varphi(\mathbf{r}(t))\, dt$ for $\varphi \in C(\T^d \times D)$. By compactness, every sequence $\nu_{T_k}$ ($T_k \to \infty$) has a weakly convergent subsequence $\nu_{T_{k_n}} \to \nu$. It suffices to show every weak limit $\nu$ equals $\mu$.
  \item \emph{Kronecker--Weyl projection:} For any nonzero $k \in \Z^d \setminus \{0\}$, $k \cdot v \ne 0$, so
  \[
    \frac{1}{T} \int_0^T e^{2\pi i k \cdot (p_0 + t v)} \, dt
    = e^{2\pi i k \cdot p_0} \frac{e^{2\pi i (k \cdot v) T} - 1}{2\pi i (k \cdot v) T} \xrightarrow[T \to \infty]{} 0,
  \]
  while for $k = 0$ the average is $1$. Since trigonometric polynomials are uniformly dense in $C(\T^d)$, the projection of $\nu$ onto $\T^d$ is exact Lebesgue measure $\lambda_d$.
  \item \emph{Domination by $\mu$:} For any measurable $E \subset \T^d$ and any $\ell \in D$,
  \[
    \nu(E \times \{\ell\}) \le \nu(E \times D) = \lambda_d(E) = \abs{D} \cdot \mu(E \times \{\ell\}),
  \]
  so $\nu \le \abs{D}\mu$. By the Radon--Nikodym theorem, $\nu$ has a bounded density $\rho = d\nu/d\mu$ with $0 \le \rho \le \abs{D}$ and $\int \rho \, d\mu = 1$.
  \item \emph{Flow invariance of $\nu$:} For any fixed shift $s > 0$, the discontinuity set $Z_s$ of $\Phi_s : \T^d \times D \to \T^d \times D$ consists of points starting on a face, ending on a face at time $s$, or sweeping across a ridge during $[0, s]$. Its projection onto $\T^d$ is a closed finite union of hyperplanes and codimension-$1$ strips, hence has $\lambda_d$-measure $0$, so $\nu(Z_s) \le \abs{D}\mu(Z_s) = 0$. For every $\varphi \in C(\T^d \times D)$, the bounded function $\varphi \circ \Phi_s$ is continuous outside the closed $\nu$-null set $Z_s$ and can be sandwiched between continuous functions agreeing with it outside open neighborhoods of $Z_s$ of arbitrarily small $\nu$-measure. Hence weak convergence passes to $\varphi \circ \Phi_s$:
  \[
    \int (\varphi \circ \Phi_s)\, d\nu
    = \lim_{n \to \infty} \frac{1}{T_{k_n}} \int_0^{T_{k_n}} \varphi(\mathbf{r}(t+s))\, dt
    = \lim_{n \to \infty} \frac{1}{T_{k_n}} \int_0^{T_{k_n}} \varphi(\mathbf{r}(t))\, dt
    = \int \varphi \, d\nu,
  \]
  as the endpoint pieces $[0, s]$ and $[T_{k_n}, T_{k_n} + s]$ contribute at most $2s \norm{\varphi}_\infty / T_{k_n} \to 0$.
  \item \emph{Conclusion:} Because $\nu$ is $\Phi_s$-invariant for every $s > 0$, its density $\rho = d\nu/d\mu$ is flow-invariant. Ergodicity of $\mu$ forces $\rho$ to be constant a.e., and $\int \rho\, d\mu = 1$ gives $\rho \equiv 1$, i.e., $\nu = \mu$. \qedhere
\end{enumerate}
\end{proof}

\subsection{One chosen label above each phase}

Because we assumed Theorem~\ref{thm:main} fails for some Kronecker list from $K(x)$, Proposition~\ref{prop:erg-to-ud} implies that normalized volume fails to be ergodic for some sublist of speeds and some connected finite polycube on those axes.

Choose a counterexample of \textbf{smallest possible dimension $d$}, and normalize its velocity as in Section~\ref{sec:cf} to $v = (1, v_2, \dots, v_d)$ with $v_i > 0$. Notice that $d \ge 2$: when $d = 1$, a connected finite $1$-dimensional polycube is a single loop of $\abs{D}$ unit intervals glued end-to-end (a circle of circumference $\abs{D}$), on which unit-speed translation is ergodic because every invariant $L^2$ function has all nonzero Fourier coefficients equal to $0$.

Since $\mu$ is not ergodic in dimension $d$, there exists a flow-invariant measurable set $A \subset \T^d \times D$ with $0 < \mu(A) < 1$. Above each phase $p \in \T^d$, define the fiber subset
\[
  S_A(p) := \{\ell \in D : (p, \ell) \in A\} \subseteq D.
\]
For each fixed $t \in \R$, almost every $p \in \T^d$ avoids ridges on $[0, t]$, so flow invariance of $A$ yields
\[
  S_A(p + tv) = w_t(p)\bigl(S_A(p)\bigr) \qquad\text{for almost every } p \in \T^d.
\]
Because $w_t(p) \in G = \langle g_1, \dots, g_d \rangle$, the $G$-orbit $G \cdot S_A(p) := \{g(S_A(p)) : g \in G\}$ is invariant under the base Kronecker translation $p \mapsto p + tv$ on $\T^d$. The base translation is ergodic: expanding any invariant $h \in L^2(\T^d)$ in a Fourier series $h(p) = \sum_{k \in \Z^d} \hat{h}(k) e^{2\pi i k \cdot p}$ gives $e^{2\pi i (k \cdot v)t}\hat{h}(k) = \hat{h}(k)$ for all $t$, forcing $\hat{h}(k) = 0$ for all $k \ne 0$ since $k \cdot v \ne 0$.

Therefore $G \cdot S_A(p)$ equals a single constant orbit $\mathcal{O}$ for almost every $p \in \T^d$. If $\abs{\mathcal{O}} = 1$, say $\mathcal{O} = \{S_0\}$, then $g(S_0) = S_0$ for all $g \in G$; transitivity of $G$ on $D$ would force $S_0 = \emptyset$ ($\mu(A) = 0$) or $S_0 = D$ ($\mu(A) = 1$), contradicting $0 < \mu(A) < 1$. Hence $\abs{\mathcal{O}} \ge 2$.

Replacing $D$ by the new finite label set $\widetilde{D} := \mathcal{O}$ (with each $g_i$ acting by $S \mapsto g_i(S)$) and setting $f(p) := S_A(p) \in \widetilde{D}$ (assigning any fixed element of $\mathcal{O}$ on the null set where $S_A(p) \notin \mathcal{O}$), we obtain:
\begin{itemize}
  \item $\abs{\widetilde{D}} \ge 2$, and $g_1, \dots, g_d$ act transitively on $\widetilde{D}$;
  \item for every fixed $t \in \R$, $f(p + tv) = w_t(p)(f(p))$ for almost every $p \in \T^d$;
  \item the graph $\Gamma_f := \{(p, f(p)) : p \in \T^d\} \subset \T^d \times \widetilde{D}$ is a flow-invariant measurable set of intermediate volume $1/\abs{\widetilde{D}} \in (0, 1)$.
\end{itemize}
From now on, we rename $\widetilde{D}$ back to $D$ and write $g_1, \dots, g_d$ for the induced permutations on $D$.

\subsection{The non-commutation graph must be connected}

Form the \emph{non-commutation graph} $\mathcal{G}$ on vertex set $\{1, 2, \dots, d\}$ by placing an edge between axes $i$ and $j$ whenever $g_i g_j \ne g_j g_i$.

Recall that $\lambda \in \R$ is an \emph{eigenfrequency} (in cycles per unit time) of a measure-preserving flow $\Phi_t$ on $(X, \mu_X)$ if there is a nonzero $F \in L^2(X, \mu_X)$ such that for every $t \in \R$, $F(\Phi_t p) = e^{2\pi i \lambda t} F(p)$ for $\mu_X$-a.e.\ $p \in X$.

\begin{proposition}[Connectedness of $\mathcal{G}$]\label{prop:connected}
For a minimal-dimension counterexample, the non-commutation graph $\mathcal{G}$ is connected.
\end{proposition}

\begin{proof}
Suppose $\mathcal{G}$ is disconnected, and partition $\{1, \dots, d\}$ into its connected components (blocks) $I_1, \dots, I_r$ with $r \ge 2$, each of size $d_s = \abs{I_s} < d$. For each block $I_s$, let $G_s := \langle g_i : i \in I_s \rangle \subseteq \mathrm{Sym}(D)$ and consider the smaller $d_s$-dimensional polycube system on $\T^{I_s} \times G_s$ where crossing face $i \in I_s$ positively acts by left multiplication $h \mapsto g_i h$. This action is transitive and its speed list $(v_i)_{i \in I_s}$ is a Kronecker sublist of dimension $d_s < d$, so by minimality of $d$ each block system $\T^{I_s} \times G_s$ is ergodic.

We establish two general lemmas to show their product is ergodic.

\emph{Step 1 (Eigenfrequencies of an ergodic finite extension).}
Suppose a flow $\Phi_t$ on $\T^m \times L$ (with $k = \abs{L}$ labels and speed list $s = (s_1, \dots, s_m)$) is ergodic, and $\lambda$ is an eigenfrequency with eigenfunction $F \ne 0$. Then $\abs{F}$ is nonzero and flow-invariant, hence constant a.e.; rescale so $\abs{F} = 1$ a.e. Form the fiber product
\[
  P(p) := \prod_{\ell \in L} F(p, \ell).
\]
Then $\abs{P(p)} = 1$ a.e. Shifting $p$ to $p + ts$ merely permutes the $k$ factors via $w_t(p)$, so
\[
  P(p + ts) = \prod_{\ell \in L} F\bigl(p + ts, w_t(p)\ell\bigr)
            = \prod_{\ell \in L} \bigl(e^{2\pi i \lambda t} F(p, \ell)\bigr)
            = e^{2\pi i (k \lambda) t} P(p) \qquad\text{for a.e.\ } p \in \T^m.
\]
Expanding $P \in L^2(\T^m)$ in a Fourier series $P(p) = \sum_{n \in \Z^m} \hat{P}(n) e^{2\pi i n \cdot p}$ yields $e^{2\pi i (n \cdot s)t}\hat{P}(n) = e^{2\pi i (k\lambda)t}\hat{P}(n)$ for all $t \in \R$. Since $\abs{P} = 1$ a.e., some $\hat{P}(n) \ne 0$, forcing $k\lambda = n \cdot s$, so $\lambda \in \Q s_1 + \dots + \Q s_m$. By $\Q$-linear independence of $v_1, \dots, v_d$, any two disjoint unions of blocks share no nonzero eigenfrequency.

\emph{Step 2 (Product of two ergodic flows with no shared nonzero eigenfrequency).}
Let $(Y, \mu_Y, T_t)$ and $(Z, \mu_Z, S_t)$ be two ergodic measure-preserving flows that are strongly continuous on $L^2$ (for any polycube flow, continuous functions supported away from cube faces are dense in $L^2$ and shift continuously for small $t$), sharing no nonzero eigenfrequency. Suppose $T_t \times S_t$ on $Y \times Z$ is not ergodic: then there exists a nonzero invariant $K \in L^2(Y \times Z)$ with $\iint K = 0$. Its partial mean $a(y) := \int_Z K(y, z)\, d\mu_Z(z)$ satisfies
\[
  a(T_t y) = \int_Z K(T_t y, z)\, d\mu_Z(z) = \int_Z K(T_t y, S_t z)\, d\mu_Z(z) = \int_Z K(y, z)\, d\mu_Z(z) = a(y),
\]
so ergodicity of $T_t$ and $\iint K = 0$ force $a(y) = 0$ a.e.; similarly $b(z) := \int_Y K(y, z)\, d\mu_Y(y) = 0$ a.e.

Let $L^2_0(Y)$ and $L^2_0(Z)$ be the mean-zero subspaces, and define the nonzero Hilbert--Schmidt (hence compact) operator $A : L^2_0(Z) \to L^2_0(Y)$ by $(A\psi)(y) := \int_Z K(y, z)\psi(z)\, d\mu_Z(z)$. Writing $U_t f = f \circ T_t$ and $V_t \psi = \psi \circ S_t$ for the unitary shift groups, the same change of variables $z \mapsto S_t z$ gives $U_t A = A V_t$ for all $t \in \R$. Taking adjoints (with $U_t^* = U_{-t}$, $V_t^* = V_{-t}$) yields $A^* U_t = V_t A^*$, hence $V_t (A^* A) = (A^* A) V_t$ for all $t \in \R$.

Since $A^* A$ is nonzero, compact, self-adjoint, and positive-semidefinite on $L^2_0(Z)$, its largest eigenvalue $\alpha > 0$ has a nonzero finite-dimensional eigenspace $E_\alpha = \ker(A^* A - \alpha I) \subset L^2_0(Z)$, invariant under every $V_t$. The commuting unitary operators $\{V_t|_{E_\alpha}\}_{t \in \R}$ are simultaneously diagonalizable on the finite-dimensional space $E_\alpha$. Pick a nonzero common eigenvector $\psi \in E_\alpha$: then $V_t \psi = \chi(t)\psi$ for a continuous homomorphism $\chi : \R \to \{w \in \C : \abs{w} = 1\}$, so $\chi(t) = e^{2\pi i \lambda t}$ for a unique $\lambda \in \R$. Because $\psi \in L^2_0(Z)$ is nonzero with mean zero and $S_t$ is ergodic, $\lambda \ne 0$. Finally, $A\psi \in L^2_0(Y)$ is nonzero since $\norm{A\psi}^2 = \langle A^* A \psi, \psi \rangle = \alpha \norm{\psi}^2 > 0$, and $U_t(A\psi) = A(V_t\psi) = e^{2\pi i \lambda t}(A\psi)$, so $\lambda \ne 0$ is a common nonzero eigenfrequency of $S_t$ and $T_t$, a contradiction. Thus $T_t \times S_t$ is ergodic.

\emph{Step 3 (Factor contradiction).}
Inductively combining blocks $I_1, \dots, I_r$ via Steps~1 and~2 shows that the product system on $\T^d \times (G_1 \times \dots \times G_r)$ is ergodic. Because no edges of $\mathcal{G}$ join distinct blocks, elements of $G_s$ and $G_{s'}$ commute for $s \ne s'$, so multiplication $\mu_{\mathrm{grp}} : G_1 \times \dots \times G_r \to G$, $(h_1, \dots, h_r) \mapsto h_1 \cdots h_r$, is a surjective group homomorphism. Fixing $\ell_0 \in D$, define
\[
  \Pi : \T^d \times (G_1 \times \dots \times G_r) \longrightarrow \T^d \times D, \qquad
  (p, h_1, \dots, h_r) \longmapsto \bigl(p,\; (h_1 \cdots h_r)(\ell_0)\bigr).
\]
Every $g \in G$ has $\abs{\ker \mu_{\mathrm{grp}}}$ preimages under $\mu_{\mathrm{grp}}$, and by transitivity and the orbit--stabilizer theorem every $\ell \in D$ is reached by $\abs{G}/\abs{D}$ elements of $G$, so $\Pi$ preserves normalized volume. Moreover, crossing face $i \in I_s$ positively multiplies $h_s$ on the left by $g_i$; since $g_i \in G_s$ commutes with $h_1, \dots, h_{s-1}$, we have $h_1 \cdots (g_i h_s) \cdots h_r = g_i(h_1 \cdots h_r)$, so $\Pi$ intertwines the flows. Thus $\Pi^{-1}(\Gamma_f)$ is a flow-invariant measurable set of volume $1/\abs{D} \in (0, 1)$ in the ergodic product $\T^d \times (G_1 \times \dots \times G_r)$, a contradiction.
\end{proof}

\section{A Fixed Disagreement Inside the Cube}\label{sec:disagreement}

We now prove two geometric properties of the single-label map $f : \T^d \to D$: every label in $D$ occurs with positive volume in every open box, and stepping along the approximating integer direction $b$ from \eqref{eq:u-approx} changes $f$ on a positive-volume interior set.

\subsection{Every label occurs in every open box}

\begin{proposition}[Full local support]\label{prop:full-support}
For every nonempty open box $U \subset (0, 1)^d$ and every label $\ell \in D$, the set $\{q \in U : f(q) = \ell\}$ has strictly positive volume.
\end{proposition}

\begin{proof}
For each interior phase $p \in (0, 1)^d$, define the local label set
\[
  S(p) := \bigl\{\ell \in D : \lambda_d(\{q \in U : f(q) = \ell\}) > 0 \text{ for every open ball } U \ni p\bigr\}.
\]
\begin{enumerate}
  \item \emph{Nonempty and locally non-increasing:} By the pigeonhole principle over the finite set $D$ on balls $B(p, 1/n)$, $S(p)$ is nonempty. If $\ell \notin S(p)$, there is an open ball $U \ni p$ on which $\{f = \ell\}$ is null, so $\ell \notin S(p')$ for all $p' \in U$. Thus each $p$ has an open neighborhood on which $S(p') \subseteq S(p)$.
  \item \emph{A ball $B_0$ where $S$ is constant:} Choose $p_0 \in (0, 1)^d$ minimizing $\abs{S(p_0)}$. On a small open ball $B_0 \subset (0, 1)^d$ around $p_0$, $S(p') \subseteq S(p_0)$ and minimality force $S(p') = S(p_0)$ for every $p' \in B_0$.
  \item \emph{Transport along ridge-free flow segments:} If the segment from $p \in (0, 1)^d$ to $q = p + tv \bmod \Z^d \in (0, 1)^d$ avoids all ridges, then every point in a small open ball $U \ni p$ shares the same crossing word $w \in G$ up to time $t$. Since $f(p' + tv) = w(f(p'))$ a.e.\ and translation preserves volume, $S(q) = w(S(p))$. In particular, local constancy of $S$ at $q$ transports to $p$.
  \item \emph{Bounded-time entry into $B_0$:} Since $v$ is Kronecker, every orbit $p + tv \bmod \Z^d$ is dense in $\T^d$ and enters $B_0$ at some positive time $t > 0$. By continuity and compactness of $\T^d$, there is a uniform bound $T > 0$ such that every $p \in \T^d$ enters $B_0$ at some forward time $t_+ \in (0, T]$ and at some backward time $t_- \in [-T, 0)$.
  \item \emph{Codimension-$2$ exceptional flats:} If $S$ fails to be locally constant at $p \in (0, 1)^d$, then both the forward segment to $p + t_+ v \in B_0$ and the backward segment to $p + t_- v \in B_0$ must hit ridges, at times $s_+ \in (0, T]$ and $s_- \in [-T, 0)$. Those two ridge hits cannot occur on the same pair of axes $\{i, j\}$ (which would force $(s_+ - s_-)v_i, (s_+ - s_-)v_j \in \Z$, hence $v_i / v_j \in \Q$). A ridge hit on $\{i, j\}$ at time $s \in [-T, T]$ solves $p_i + s v_i = k_i$ and $p_j + s v_j = k_j$ for integers $\abs{k_l} \le 1 + T v_l$; eliminating $s$ gives
  \[
    v_j p_i - v_i p_j = v_j k_i - v_i k_j.
  \]
  Its normal vector $v_j e_i - v_i e_j$ has support $\{i, j\}$. For two distinct unordered pairs $\{i, j\} \ne \{i', j'\}$, the two normal vectors have different supports (as all $v_l > 0$), so they are linearly independent, and their simultaneous solution set is an affine flat of codimension $2$. Let $\mathcal{E} \subset (0, 1)^d$ be the finite union of these codimension-$2$ flats.
  \item \emph{Constancy outside $\mathcal{E}$:} Given any $p, q \in (0, 1)^d \setminus \mathcal{E}$, for each flat $F \subset \mathcal{E}$ the affine spans of $F \cup \{p\}$ and $F \cup \{q\}$ have dimension at most $d - 1$, hence volume $0$. Picking $r \in (0, 1)^d$ outside their finite union ensures that the straight segments $[p, r]$ and $[r, q]$ lie in the open set $(0, 1)^d \setminus \mathcal{E}$, where $S$ is locally constant. Hence $S(p) = S(r) = S(q)$, so $S$ equals a single nonempty constant set $S_0 \subseteq D$ on $(0, 1)^d \setminus \mathcal{E}$.
  \item \emph{Transitivity forces $S_0 = D$:} For each axis $i \in \{1, \dots, d\}$, a small shift $+\epsilon v$ carries a small box just below $\{p_i = 1\}$ across only face~$i$ to a box just above $\{p_i = 0\}$. Since $\lambda_d(\mathcal{E}) = 0$, we can choose $p_- \notin \mathcal{E}$ with $p_+ = p_- + \epsilon v \bmod \Z^d \notin \mathcal{E}$; transport gives $S_0 = S(p_+) = g_i(S(p_-)) = g_i(S_0)$. Transitivity of $G = \langle g_1, \dots, g_d \rangle$ on $D$ forces $S_0 = D$.
\end{enumerate}
Every nonempty open box $U \subset (0, 1)^d$ contains a point $p \in U \setminus \mathcal{E}$, where $S(p) = D$.
\end{proof}

\subsection{Finding a disagreement along the integer direction \texorpdfstring{$b$}{b}}

Recall the sequence of approximating vectors $u = a + \gamma b$ from \eqref{eq:u-approx} (indexed by $B = \lceil e^{C N_j} \rceil \to \infty$), with $b \in \Z^d$, $b_1 = 0$, and $b_i \ne 0$ for all $i \ge 2$. Normalize $b$ to unit max-norm:
\[
  w_B := \frac{b}{\abs{b}_\infty} \in [-1, 1]^d, \qquad (w_B)_1 = 0, \qquad \abs{w_B}_\infty = 1.
\]
By compactness of the unit sphere of $\abs{\cdot}_\infty$, pass to a subsequence $B \to \infty$ along which $w_B \to w \in [-1, 1]^d$ (still satisfying $w_1 = 0$ and $\abs{w}_\infty = 1$). Since $w_1 / v_1 = 0$ while $w_k / v_k \ne 0$ for some $k$, the map $i \mapsto w_i / v_i$ is nonconstant on $\{1, \dots, d\}$. Because the non-commutation graph $\mathcal{G}$ is connected (Proposition~\ref{prop:connected}), there exists an edge $\{i, j\}$ of $\mathcal{G}$ ($g_i g_j \ne g_j g_i$) such that
\[
  \frac{w_i}{v_i} \ne \frac{w_j}{v_j}, \qquad\text{i.e.,}\qquad v_i w_j - v_j w_i \ne 0.
\]
Thus the $2$-dimensional projections $(v_i, v_j)$ and $(w_i, w_j)$ are linearly independent.

\begin{proposition}[Interior disagreement along $w$ and $w_B$]\label{prop:disagreement}
There exist a step size $h \in (0, 1/4)$, an interior margin $\kappa > 0$, and a volume bound $\rho > 0$ such that for all sufficiently large $B$ in our subsequence, the set
\[
  P_B := \bigl\{p \in \T^d : f(p + h w_B) \ne f(p) \text{ and } [p, p + h w_B] \subset [\kappa, 1 - \kappa]^d\bigr\}
\]
has volume $\lambda_d(P_B) \ge \rho$.
\end{proposition}

\begin{proof}
We first show there exists $h \in (0, 1/4)$ such that $f(p + h w) \ne f(p)$ on a positive-volume set of points $p$ with $[p, p + hw] \subset (0, 1)^d$. Suppose for contradiction that for every $h \in (0, 1/4)$, $f(p + hw) = f(p)$ for a.e.\ $p$ with $[p, p + hw] \subset (0, 1)^d$.
\begin{enumerate}
  \item \emph{Extending invariance across a single open face:} Take a tiny open ball $U \subset \R^d$ straddling a single open face $\{q_l = 1\}$, away from all other faces and ridges. Define the continued label $\tilde{f}$ on $U$ by $\tilde{f}(q) = f(q)$ for $q_l < 1$ and $\tilde{f}(q) = g_l^{-1}(f(q \bmod \Z^d))$ for $q_l > 1$. Shifting $U$ backward by $-\epsilon v$ (for small $\epsilon > 0$) pushes $U - \epsilon v$ strictly inside $(0, 1)^d$ since $v_l > 0$. Flowing forward by $+\epsilon v$ crosses face~$l$ if and only if $q_l > 1$, so $\tilde{f}(q) = f(q - \epsilon v)$ for a.e.\ $q \in U$. Since short steps along $w$ inside $(0, 1)^d$ preserve $f$ a.e., short steps along $w$ inside $U$ preserve $\tilde{f}$ a.e., meaning a short step along $w$ crossing face~$l$ transports $f$ by $g_l^{\pm 1}$.
  \item \emph{Transport along any ridge-free step $\pm t w$:} Cover the complement of the ridges in $\R^d$ by a countable family of tiny open balls, each either inside a shifted cube or straddling a single open face. For any fixed $t > 0$, almost every $p \in \T^d$ has $[p, p + tw]$ avoiding all ridges. For each such $p$, compactness yields an integer $M \ge 1$ and a finite chain of balls from the countable cover such that every sub-step of length $t/M$ lies inside one ball; applying Step~1 at each sub-step gives transport a.e.\ on the open set of points sharing that chain, and taking the countable union over all $M \ge 1$ and finite chains exhausts a.e.\ $p \in \T^d$. Transport along $-tw$ follows by replacing $p$ with $p - tw$.
  \item \emph{Parallelogram loop around the $(i, j)$ corner:} Because $(v_i, v_j)$ and $(w_i, w_j)$ are linearly independent, form a tiny parallelogram in $\R^d$ with sides $sv$ and $tw$ ($s, t > 0$ small) whose $(i, j)$-projection is centered at $(1, 1)$:
  \[
    p_0 \xrightarrow{\;+sv\;} p_1 \xrightarrow{\;+tw\;} p_2 \xrightarrow{\;-sv\;} p_3 \xrightarrow{\;-tw\;} p_0,
  \]
  with $(p_{0,i}, p_{0,j}) = (1, 1) - \frac{1}{2}s(v_i, v_j) - \frac{1}{2}t(w_i, w_j)$ and $p_{0,l} = 1/2$ for all $l \notin \{i, j\}$. Choose $s, t > 0$ small with $s v_i \ne \pm t w_i$ and $s v_j \ne \pm t w_j$ so no vertex lies on $\{p_i = 1\}$ or $\{p_j = 1\}$. Then no coordinate $l \notin \{i, j\}$ approaches $0$ or $1$, while in the $(p_i, p_j)$-plane the four rays $\pm e_i, \pm e_j$ from $(1, 1)$ exit the convex parallelogram in strictly alternating cyclic order (Figure~\ref{fig:parallelogram}). Thus the loop crosses faces $i$ and $j$ exactly four times in alternating order with opposite signs, giving a commutator crossing word $c = g_i^{\sigma_i} g_j^{\sigma_j} g_i^{-\sigma_i} g_j^{-\sigma_j}$ (or a cyclic conjugate, $\sigma_i, \sigma_j \in \{+1, -1\}$).

  On a small open box $U$ around $p_0$, every point traces the same four crossings and returns to itself. Since both $\pm sv$ (flow invariance) and $\pm tw$ (Step~2) transport $f$ by the crossing word, $c(f(p)) = f(p)$ for a.e.\ $p \in U$. By Proposition~\ref{prop:full-support}, every $\ell \in D$ occurs on a positive-volume subset of $U$, forcing $c(\ell) = \ell$ for all $\ell \in D$. Hence $c = \id$, so $g_i g_j = g_j g_i$, contradicting that $\{i, j\}$ is an edge of $\mathcal{G}$.
\end{enumerate}

To pass from $w$ to $w_B$ with an interior margin, write $(0, 1)^d = \bigcup_{n=1}^\infty [1/n, 1-1/n]^d$ and choose $\kappa > 0$ so that the set of points $p$ with $f(p + hw) \ne f(p)$ and $[p, p + hw] \subset [2\kappa, 1 - 2\kappa]^d$ has volume at least $2\rho > 0$. Along our subsequence $w_B \to w$, once $\abs{h w_B - h w}_\infty < \kappa$, every such segment $[p, p + hw_B]$ stays inside $[\kappa, 1 - \kappa]^d$. By continuity of translation in measure on each of the finitely many sets $\{f = \ell\}$, we have $\lambda_d(\{p : f(p + h w_B) \ne f(p + hw)\}) \to 0$. Once this volume drops below $\rho$, we obtain $\lambda_d(P_B) \ge 2\rho - \rho = \rho$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.96, >=Stealth]
  \draw[ink!45, dashed, thick] (-2.6,0) -- (3.00,0);
  \node[ink, below, font=\scriptsize] at (2.68,-0.08) {wall $p_j = 1$};
  \draw[ink!45, dashed, thick] (0,-2.0) -- (0,2.05);
  \node[ink, above, font=\scriptsize] at (0,2.05) {wall $p_i = 1$};
  \fill[ink] (0,0) circle (2.2pt);
  \node[ink, above left, font=\scriptsize, fill=seabg, inner sep=1pt] at (-0.08,0.08) {$(1,1)$};

  \coordinate (P0) at (-1.0,-1.5);
  \coordinate (P1) at (1.8,-0.7);
  \coordinate (P2) at (1.0,1.5);
  \coordinate (P3) at (-1.8,0.7);

  \fill[seabg, opacity=0.65] (P0) -- (P1) -- (P2) -- (P3) -- cycle;

  \draw[sea, very thick, ->] (P0) -- (P1);
  \draw[warm, very thick, ->] (P1) -- (P2);
  \draw[sea, very thick, ->] (P2) -- (P3);
  \draw[warm, very thick, ->] (P3) -- (P0);

  \node[sea, below, font=\footnotesize\bfseries] at (1.76,-0.88) {$+sv$};
  \node[warm, right, font=\footnotesize\bfseries] at (1.42,0.88) {$+tw$};
  \node[sea, above, font=\footnotesize\bfseries] at (-1.72,0.88) {$-sv$};
  \node[warm, left, font=\footnotesize\bfseries] at (-1.42,-0.88) {$-tw$};

  \fill[ink] (0,-1.214) circle (2.6pt);
  \node[ink, below right, font=\scriptsize\bfseries] at (0.04,-1.30) {1.\ $+i$ ($g_i$)};
  \fill[ink] (1.545,0) circle (2.6pt);
  \node[ink, above right, font=\scriptsize\bfseries] at (1.60,0.08) {2.\ $+j$ ($g_j$)};
  \fill[ink] (0,1.214) circle (2.6pt);
  \node[ink, above left, font=\scriptsize\bfseries] at (-0.04,1.30) {3.\ $-i$ ($g_i^{-1}$)};
  \fill[ink] (-1.545,0) circle (2.6pt);
  \node[ink, above left, font=\scriptsize\bfseries] at (-1.60,0.08) {4.\ $-j$ ($g_j^{-1}$)};

  \draw[warm!80!black, fill=warmbg, thick] (-1.20,-1.70) rectangle (-0.80,-1.30);
  \node[warm!80!black, below left, font=\scriptsize\bfseries] at (-0.85,-1.72) {open box $U$};

  \node[anchor=west, align=left, text width=5.4cm, font=\small] at (3.90, 0.05) {%
    \textbf{\color{ink}Why this forces $g_i g_j = g_j g_i$:}\\[4pt]
    Every starting point $p \in U$ traces the same four alternating wall crossings around $(1,1)$ and returns to $p$.\\[4pt]
    Because both $\pm sv$ and $\pm tw$ transport $f$ by the crossing word, returning to $p$ forces
    \[
      c(f(p)) = f(p) \quad\text{for a.e.\ } p \in U.
    \]
    By Proposition~\ref{prop:full-support}, every label $\ell \in D$ occurs in $U$, so $c = \id$, hence $g_i g_j = g_j g_i$.
  };
\end{tikzpicture}
\vspace{-2pt}
\caption{The parallelogram loop in the $(p_i, p_j)$-plane centered at the corner $(1, 1)$. Walking around its boundary crosses walls $i$ and $j$ in strictly alternating order, producing the commutator $c$.}
\label{fig:parallelogram}
\end{figure}

\section{Golden-Circle Collapse and Separating the Cuts}\label{sec:cuts}

Fix a large scale $B$ from our subsequence in Section~\ref{sec:disagreement}, with its approximating velocity $u = a + \gamma b$ satisfying \eqref{eq:u-approx}. For any base phase $p \in \T^d$, consider the closed $1$-dimensional \emph{integer circle} parameterized by $z \in \T = \R/\Z$:
\[
  z \longmapsto p + z b \pmod{\Z^d}, \qquad 0 \le z < 1.
\]
(We measure all lengths in the circle parameter $z \in [0, 1)$, even if $\gcd(b_1, \dots, b_d) > 1$ causes the circle to retrace its image on $\T^d$.) Flowing from $p + zb$ with the approximating velocity $u = a + \gamma b$ for any \emph{integer time} $r \in \Z$ gives
\[
  (p + zb) + r u = p + zb + ra + r\gamma b \equiv p + (z + r\gamma) b \pmod{\Z^d},
\]
because $ra \in \Z^d$ vanishes modulo~$1$. At every integer time $r$, the $d$-dimensional approximating flow collapses onto this $1$-dimensional circle as a rotation by $r\gamma \pmod 1$. The disagreement segment $[p, p + h w_B]$ from Proposition~\ref{prop:disagreement} is simply the short arc $0 \le z \le h/\abs{b}_\infty < 1/4$ on this circle.

\subsection{Fibonacci scales \texorpdfstring{$q$}{q} and bad approximability of \texorpdfstring{$\gamma$}{gamma}}

For $s \in \R$, let $\norm{s} := \min_{k \in \Z} \abs{s - k}$ denote the circular distance to the nearest integer.

\begin{lemma}[Bad approximability of $\gamma$]\label{lem:bad-gamma}
For every nonzero integer $J \in \Z \setminus \{0\}$, $\norm{J\gamma} \ge \dfrac{1}{3\abs{J}}$.
\end{lemma}

\begin{proof}
Let $K \in \Z$ be the integer nearest to $J\gamma$, so $\abs{J\gamma - K} = \norm{J\gamma} \le \frac{1}{2}$. Since $J \ne 0$ and $\gamma \notin \Q$, $(J\gamma - K)(J\gamma' - K) = -J^2 + JK + K^2$ is a nonzero integer, hence of absolute value at least $1$. Meanwhile, $\abs{J\gamma' - K} = \abs{J(\gamma' - \gamma) + (J\gamma - K)} \le \sqrt{5}\abs{J} + \frac{1}{2} \le 3\abs{J}$. Dividing gives $\norm{J\gamma} \ge \frac{1}{3\abs{J}}$.
\end{proof}

We consider convergent denominators $q$ of $\gamma = [0; 1, 1, 1, \dots]$---that is, Fibonacci numbers $q = F_n$---lying in the range
\[
  B^2 \le q \le \exp(B^{10}/4).
\]

\subsection{Marking the cuts in \texorpdfstring{$z$}{z} where crossing words can change}

For a fixed phase $p$ and scale $q$, we record the circle parameters $z \in [0, 1)$ at which the approximating flow $t \mapsto (p + zb) + tu$ over times $\abs{t} \le 2q$ encounters a face at an integer time or a ridge at a continuous time:
\begin{enumerate}
  \item \emph{Endpoint events (landing on a face at an integer time $r$ with $\abs{r} \le 2q$):}
  On axis $i \in \{1, \dots, d\}$, $(p_i + z b_i) + r u_i = k_i \in \Z$ rewrites as
  \[
    b_i z = -p_i + k_i - r a_i - \gamma r b_i.
  \]
  For $i = 1$, $u_1 = m \in \Z$ and $b_1 = 0$, so $p_1 + r m \notin \Z$ whenever $p_1 \in (0, 1)$; axis~$1$ produces no endpoint cuts. For each $i \ge 2$, $b_i \ne 0$, yielding
  \[
    z = \frac{-p_i + (k_i - r a_i) + \gamma(-r b_i)}{b_i}.
  \]
  \item \emph{Tie events (hitting a ridge on two axes $i < j$ at continuous time $t$ with $\abs{t} \le 2q$):}
  Eliminating $t$ from $p_i + z b_i + t u_i = k_i \in \Z$ and $p_j + z b_j + t u_j = k_j \in \Z$ gives
  \[
    (b_i u_j - b_j u_i)\, z = -u_j p_i + u_i p_j + u_j k_i - u_i k_j.
  \]
  Substituting $u_l = a_l + \gamma b_l$, the $\gamma b_i b_j$ terms cancel completely:
  \[
    D_{ij} := b_i u_j - b_j u_i = b_i a_j - b_j a_i \in \Z.
  \]
  Moreover, $D_{ij} \ne 0$: if $i = 1$ then $D_{1j} = -b_j m \ne 0$, while if $i, j \ge 2$ then $b_i u_j = b_j u_i$ would force $u_j / u_i = b_j / b_i \in \Q$, contradicting Lemma~\ref{lem:transcendental}(3). Since $\abs{a_l}, \abs{b_l} \le B$, we have $1 \le \abs{D_{ij}} \le 2B^2$. Expanding $u_j k_i - u_i k_j = (a_j k_i - a_i k_j) + \gamma(b_j k_i - b_i k_j)$, we also note that $p_l \in [0, 1]$, $z \in [0, 1)$, $\abs{t} \le 2q$, and $\abs{u_l} \le 2B$ imply $\abs{k_l} = O(B q)$.
\end{enumerate}

Calling each axis $i \ge 2$ (endpoint events) and each unordered pair $\{i, j\}$ with $1 \le i < j \le d$ (tie events) a \emph{family} of cuts (there are $(d-1) + \binom{d}{2} = O(1)$ families), every cut has the unified form
\[
  z = \frac{F(p) + A + \gamma J}{D_0} \pmod{1},
\]
where $F(p)$ is $-p_i$ (endpoint family $i \ge 2$) or $-u_j p_i + u_i p_j$ (tie family $\{i, j\}$), $D_0 \in \Z$ is $b_i$ or $D_{ij}$ with $1 \le \abs{D_0} \le 2B^2$, and $A, J \in \Z$ satisfy $\abs{J} = O(B^2 q)$.

Within any single family, the pair $(A, J)$ determines the underlying event uniquely: in endpoint family $i$, $J = -r b_i$ determines $r$ and $A = k_i - r a_i$ determines $k_i$; in tie family $\{i, j\}$, the matrix $\bigl(\begin{smallmatrix} a_j & -a_i \\ b_j & -b_i \end{smallmatrix}\bigr)$ has determinant $-D_{ij} \ne 0$, so $(A, J)$ determines $(k_i, k_j)$ and hence $t$. Consequently, if two events in the same family produce the same cut $z_1 \equiv z_2 \pmod 1$, then $(A_1 - A_2) + \gamma(J_1 - J_2) = m_0 D_0$ for some $m_0 \in \Z$; irrationality of $\gamma$ forces $J_1 = J_2$ and $A_1 - A_2 = m_0 D_0$, which shifts $z \mapsto z + m_0$ and corresponds to the \emph{exact same time} ($r$ or $t$).

\subsection{Separating all cuts by \texorpdfstring{$\Delta = \eta / (B^8 q)$}{Delta = eta / (B\textasciicircum 8 q)}}

\begin{proposition}[Spacing of cuts]\label{prop:cut-spacing}
Fix a small constant $\eta > 0$. For any scale $q \in [B^2, \exp(B^{10}/4)]$, outside an exceptional set of phases $p \in \T^d$ of volume $O(\eta)$ (with implied constant independent of $B, q, \eta$), any two cuts $z_1, z_2$---either distinct cuts from the same family, or any two cuts from different families---have circular spacing
\[
  \norm{z_1 - z_2} \ge \Delta := \frac{\eta}{B^8 q}.
\]
\end{proposition}

\begin{proof}
We examine same-family and different-family pairs separately.

\emph{Case 1: Two distinct cuts $z_1 \not\equiv z_2 \pmod 1$ from the same family.}
Because $F(p)$ and $D_0$ coincide, $p$ cancels:
\[
  z_1 - z_2 = \frac{(A_1 - A_2) + \gamma(J_1 - J_2)}{D_0}.
\]
If $J_1 = J_2$, then $A_1 - A_2$ is not a multiple of $D_0$, so $\norm{z_1 - z_2} \ge 1/\abs{D_0} \ge 1/(2B^2) > \Delta$. If $J_1 \ne J_2$, then $1 \le \abs{J_1 - J_2} = O(B^2 q)$. Using $\abs{D_0}\norm{s} \ge \norm{D_0 s}$ and Lemma~\ref{lem:bad-gamma},
\[
  \abs{D_0}\norm{z_1 - z_2} \ge \norm{D_0(z_1 - z_2)} = \norm{(J_1 - J_2)\gamma} \ge \frac{1}{3\abs{J_1 - J_2}} \ge \frac{c_1}{B^2 q},
\]
so $\norm{z_1 - z_2} \ge c_1 / (\abs{D_0} B^2 q) \ge c_1' / (B^4 q) > \Delta$ for all large $B$. Thus Case~1 holds for every $p \in \T^d$.

\emph{Case 2: Two cuts $z_1, z_2$ from different families $\mathcal{F}_1 \ne \mathcal{F}_2$.}
Write $z_1 = (F_1(p) + A_1 + \gamma J_1)/M_1$ and $z_2 = (F_2(p) + A_2 + \gamma J_2)/M_2$, where $1 \le \abs{M_1}, \abs{M_2} \le 2B^2$ and $\abs{J_1}, \abs{J_2} = O(B^2 q)$. If $\norm{z_1 - z_2} < \Delta$, then
\[
  \norm{M_1 M_2(z_1 - z_2)} < \abs{M_1 M_2}\Delta \le 4B^4 \Delta.
\]
Modulo~$1$, the integer term $M_2 A_1 - M_1 A_2$ vanishes, leaving
\[
  M_1 M_2(z_1 - z_2) \equiv L(p) + \gamma J' \pmod{1},
\]
where $L(p) := M_2 F_1(p) - M_1 F_2(p)$ and $J' := M_2 J_1 - M_1 J_2$ satisfies $\abs{J'} = O(B^4 q)$ (giving only $O(B^4 q)$ values of $J'$).

Because $\mathcal{F}_1 \ne \mathcal{F}_2$, the coordinate supports $S_1, S_2 \subset \{1, \dots, d\}$ of $F_1$ and $F_2$ are distinct. Pick an axis $l$ in one support and not the other (say $l \in S_1 \setminus S_2$). Then $p_l$ appears only in $F_1(p)$, with coefficient $c_l$ equal to $\pm M_2$ or $\pm M_2 u_{l'}$, so $\abs{c_l} \ge \min(1, c_0) > 0$, bounded below independently of $B$ and $q$.

Fix $\varepsilon > 0$. Holding all $p_k$ ($k \ne l$) fixed and letting $p_l$ range over $[0, 1)$, write $L(p) + \gamma J' = c_l p_l + \theta$. As $p_l$ varies over $[0, 1)$, the quantity $c_l p_l + \theta$ sweeps an interval of length $\abs{c_l}$, which meets at most $\abs{c_l} + 2$ of the width-$2\varepsilon$ bad intervals around integers. Hence the $1$-dimensional measure of bad $p_l \in [0, 1)$ is at most $\frac{(\abs{c_l}+2)2\varepsilon}{\abs{c_l}} = (1 + 2/\abs{c_l})2\varepsilon \le C_1 \varepsilon$. Integrating over the remaining $d - 1$ coordinates by Fubini's theorem gives $\lambda_d(\{p \in \T^d : \norm{L(p) + \gamma J'} < \varepsilon\}) \le C_1 \varepsilon$. Applying this with $\varepsilon = 4B^4 \Delta$ and summing over the $O(1)$ pairs of families and $O(B^4 q)$ choices of $J'$ bounds the exceptional volume by $O(1) \cdot O(B^4 q) \cdot O(B^4 \Delta) = O(B^8 q \Delta) = O(\eta)$.
\end{proof}

\section{Counting Disagreement Across Many Scales}\label{sec:counting}

We now complete the proof of Theorem~\ref{thm:main}. Fix a large $B$ from our subsequence in Proposition~\ref{prop:disagreement}, with disagreement set $P_B$ ($\lambda_d(P_B) \ge \rho$). Say that a scale $q \in [B^2, \exp(B^{10}/4)]$ is \emph{separated at $p$} if all cuts at scale $q$ have circular spacing at least $\Delta = \eta / (B^8 q)$.

\subsection{One-sided stability of crossing words for the true velocity \texorpdfstring{$mv$}{mv}}

Define the ball radius
\[
  R_q := \frac{c_2 \Delta}{B} = \frac{c_2 \eta}{B^9 q},
\]
with $c_2 := \frac{1}{50}$, and write $B_\infty(p_0, r) := \{p' \in \T^d : \abs{p' - p_0}_\infty \le r\}$.

\begin{lemma}[One-sided crossing-word stability]\label{lem:stability}
Let $p \in P_B$, let $q$ be separated at $p$, and let $p + zb$ be any point on the test segment $[p, p + h w_B]$. For all sufficiently large $B$, there exists a time sign $\sigma \in \{+1, -1\}$ such that all points in $\mathcal{B} = B_\infty(p + zb, R_q)$ have the exact same crossing word at every integer time $\sigma r$ ($1 \le r \le q$) under the \emph{true} velocity $m v$.
\end{lemma}

\begin{proof}
For large $B$, $R_q \ll \kappa$, so $\mathcal{B} \subset [\kappa/2, 1-\kappa/2]^d$ stays away from every face. Since $\mathcal{B}$ is connected, the crossing word at time $\sigma r$ can vary on $\mathcal{B}$ only if some $p' \in \mathcal{B}$ experiences either an endpoint hit at an integer time $r$ ($1 \le \abs{r} \le q$) or a ridge tie at a continuous time $t$ ($0 < \abs{t} \le q$) under $mv$.
\begin{enumerate}
  \item \emph{True endpoint event at integer time $r$ ($1 \le \abs{r} \le q$):}
  Axis $i = 1$ cannot hit an integer because $(mv)_1 = m \in \Z$ and $p'_1 \in [\kappa/2, 1-\kappa/2]$. For $i \ge 2$, $p'_i + r(mv)_i = k_i \in \Z$ implies
  \[
    \abs{(p_i + z b_i + r u_i) - k_i} \le \abs{p'_i - (p_i + z b_i)} + \abs{r}\abs{(mv)_i - u_i} \le R_q + q e^{-B^{10}}.
  \]
  Dividing by the nonzero integer $b_i$ ($\abs{b_i} \ge 1$) produces an exact approximating endpoint cut $z_* = (k_i - p_i - r u_i)/b_i$ with the same integer time $r$ and $\abs{z_* - z} \le R_q + q e^{-B^{10}} < \Delta/10$, since $R_q = c_2 \Delta / B < \Delta/20$ and $q \le e^{B^{10}/4}$ makes $q e^{-B^{10}} \le e^{-\frac{3}{4} B^{10}} \ll \Delta$.
  \item \emph{True tie event at continuous time $t$ ($0 < \abs{t} \le q$):}
  Because $p' \in [\kappa/2, 1-\kappa/2]^d$ must travel at least $\kappa/2$ to reach any wall at speed $(mv)_i \le 2B$, we have $\abs{t} \ge \frac{\kappa}{4B} =: c_3 / B$. Now $p'_i + t(mv)_i = k_i$ and $p'_j + t(mv)_j = k_j$ give
  \[
    p_i + z b_i + t u_i - k_i = \delta_i, \qquad p_j + z b_j + t u_j - k_j = \delta_j, \qquad \abs{\delta_i}, \abs{\delta_j} \le R_q + q e^{-B^{10}}.
  \]
  Solving $p_i + z_* b_i + t_* u_i = k_i$ and $p_j + z_* b_j + t_* u_j = k_j$ for $(\Delta z, \Delta t) = (z_* - z, t_* - t)$ gives
  \[
    \begin{pmatrix} \Delta z \\ \Delta t \end{pmatrix}
    = \frac{1}{D_{ij}} \begin{pmatrix} u_j & -u_i \\ -b_j & b_i \end{pmatrix}
      \begin{pmatrix} -\delta_i \\ -\delta_j \end{pmatrix}.
  \]
  Since $D_{ij} \in \Z \setminus \{0\}$ ($\abs{D_{ij}} \ge 1$) and $\abs{b_l}, \abs{u_l} \le 2B$,
  \[
    \max\bigl(\abs{z_* - z},\, \abs{t_* - t}\bigr) \le 4 B (R_q + q e^{-B^{10}}) = 4 c_2 \Delta + 4 B q e^{-B^{10}} < \frac{\Delta}{10}
  \]
  for $c_2 = \frac{1}{50}$ and $B$ large. Thus $\abs{t_*} \le q + \Delta/10 < 2q$, and $t_*$ keeps the same sign as $t$ because $\abs{t} \ge c_3/B \gg \Delta/10$. Reducing $z_*$ modulo~$1$ shifts $(k_i, k_j)$ by $(-m_0 b_i, -m_0 b_j)$ without changing $t_*$.
\end{enumerate}
If both signs $\sigma = +1$ and $\sigma = -1$ had a bad event on $\mathcal{B}$, we would obtain two approximating cuts $z_*^+$ (positive time) and $z_*^-$ (negative time) with $\norm{z_*^+ - z_*^-} < \Delta/5 < \Delta$. By separation of cuts at $p$, they cannot lie in different families nor be distinct cuts in the same family; and by Section~\ref{sec:cuts}, two same-family events with the same cut modulo~$1$ must have the same time, hence the same sign. Thus at least one sign $\sigma \in \{+1, -1\}$ has no bad events on $\mathcal{B}$.
\end{proof}

\subsection{Retaining many scales, the exceptional set \texorpdfstring{$E_B$}{E\_B}, and picking one good \texorpdfstring{$p$}{p}}

Fix $D_1 := 13$. Since consecutive Fibonacci numbers grow by a factor $\approx \phi$, taking every $s_0$-th Fibonacci number (with $\phi^{s_0} > 2 D_1$) gives a thinned list of convergent denominators
\[
  B^2 \le q_1 < q_2 < \dots < q_M \le \exp(B^{10}/4) \qquad\text{with}\qquad \frac{q_{k+1}}{q_k} \ge D_1 \quad\text{for all } k.
\]
Since $\ln(\exp(B^{10}/4)/B^2) = \frac{1}{4}B^{10} - 2\ln B$ and each step multiplies $q_k$ by a bounded factor, $M \ge c_4 B^{10}$ for a fixed constant $c_4 > 0$ independent of $B$.

By Proposition~\ref{prop:cut-spacing}, for each scale $q$, the volume of phases $p$ where $q$ fails to be separated is at most $C_{\mathrm{cut}}\eta$ for a constant $C_{\mathrm{cut}}$ independent of $B, q, \eta$. Fix $\eta > 0$ small enough, once and for all, so that $2 C_{\mathrm{cut}}\eta < \rho/4$.

Set $r_{\max} := 3 \max_k R_{q_k} \le \frac{3 c_2 \eta}{B^{11}} \to 0$ as $B \to \infty$, and define the non-density set
\[
  E_B := \left\{p' \in \T^d : \sup_{0 < r \le r_{\max}} \frac{\lambda_d\bigl(\{q' \in B_\infty(p', r) : f(q') \ne f(p')\}\bigr)}{\lambda_d(B_\infty(p', r))} > \frac{1}{20 \cdot 3^d}\right\}.
\]
By the Lebesgue density theorem applied to each of the finitely many measurable sets $\{f = \ell\}$, we have $\lambda_d(E_B) \to 0$ as $B \to \infty$ (i.e., $\lambda_d(E_B) = o(1)$). For each $p \in \T^d$, let
\[
  L_B(p) := \bigl|\{z \in \T : p + zb \in E_B\}\bigr| = \int_0^1 \mathbf{1}_{E_B}(p + zb)\, dz.
\]
By Fubini's theorem and translation invariance of $\lambda_d$, $\int_{\T^d} L_B(p)\, dp = \lambda_d(E_B) = o(1)$.

Now bound three bad sets of $p \in \T^d$:
\begin{enumerate}
  \item $\lambda_d(\{p : p \in E_B \text{ or } p + hw_B \in E_B\}) \le 2\lambda_d(E_B) < \rho/4$ for large $B$.
  \item Writing $N_{\mathrm{bad}}(p)$ for the number of retained scales $q_k$ not separated at $p$, we have $\int_{\T^d} N_{\mathrm{bad}}(p)\, dp \le M C_{\mathrm{cut}}\eta$, so Markov's inequality gives
  \[
    \lambda_d\bigl(\{p : N_{\mathrm{bad}}(p) > M/2\}\bigr) \le \frac{M C_{\mathrm{cut}}\eta}{M/2} = 2 C_{\mathrm{cut}}\eta < \frac{\rho}{4}.
  \]
  \item By Markov's inequality, $\lambda_d\bigl(\{p : L_B(p) > \frac{4}{\rho}\lambda_d(E_B)\}\bigr) \le \rho/4$.
\end{enumerate}
Together these three sets have volume $< \frac{3}{4}\rho < \rho \le \lambda_d(P_B)$. Hence there exists a phase $p \in P_B$ such that:
\begin{itemize}
  \item $p, p + hw_B \notin E_B$ (with $f(p) \ne f(p + hw_B)$);
  \item at least $M/2 \ge \frac{1}{2} c_4 B^{10}$ retained scales $q$ are separated at $p$;
  \item $L_B(p) \le \frac{4}{\rho}\lambda_d(E_B) = o(1)$ as $B \to \infty$.
\end{itemize}

\subsection{Finding a balanced ball and generating \texorpdfstring{$q$}{q} disjoint arcs inside \texorpdfstring{$E_B$}{E\_B}}

Fix this good phase $p$, and take any one of its $\ge M/2$ separated scales $q$. For $z \in [0, h/\abs{b}_\infty]$, consider $\mathcal{B}(z) := B_\infty(p + zb, R_q)$ (noting $R_q \le r_{\max}$). Set $\ell_0 := f(p)$ and $\ell_1 := f(p + hw_B) \ne \ell_0$. Since $p \notin E_B$, the fraction $\alpha_{\ell_0}(0)$ of $\mathcal{B}(0)$ carrying label $\ell_0$ is at least $1 - \frac{1}{20 \cdot 3^d} > \frac{9}{10}$; since $p + hw_B \notin E_B$, label $\ell_1$ occupies $> \frac{9}{10}$ of $\mathcal{B}(h/\abs{b}_\infty)$, so $\alpha_{\ell_0}(h/\abs{b}_\infty) < \frac{1}{10}$. By continuity of $\alpha_{\ell_0}(z)$ and the Intermediate Value Theorem, there exists $z_q \in (0, h/\abs{b}_\infty)$ with $\alpha_{\ell_0}(z_q) = \frac{1}{2}$. Thus every label $\ell \in D$ occupies at most $\frac{1}{2}$ (in particular, at most $\frac{9}{10}$) of $\mathcal{B}(z_q)$.

By Lemma~\ref{lem:stability}, choose $\sigma \in \{+1, -1\}$ so that for every integer $1 \le r \le q$, the true flow $\Phi_{\sigma r}^{mv}$ applies one constant crossing word $w_r \in G$ to the entire ball $\mathcal{B}(z_q)$. Then each translated ball
\[
  \mathcal{B}_r := B_\infty(p^{(r)}, R_q), \qquad p^{(r)} := p + z_q b + \sigma r m v \pmod{\Z^d},
\]
has every label occupying at most $\frac{9}{10}$ of its volume. Since $\sigma r u \equiv \sigma r \gamma b \pmod{\Z^d}$, the max-norm distance on $\T^d$ from $p^{(r)}$ to $p + (z_q + \sigma r \gamma)b \pmod{\Z^d}$ is at most $\abs{\sigma r(mv - u)}_\infty \le q e^{-B^{10}} \ll R_q$. Define the $q$ circle arcs
\[
  I_{q,r} := \left[z_q + \sigma r \gamma - \frac{R_q}{2 B},\; z_q + \sigma r \gamma + \frac{R_q}{2 B}\right] \subset \T \qquad (r = 1, \dots, q),
\]
and set $U_q := \bigcup_{r=1}^q I_{q,r}$. For every $z \in I_{q,r}$, putting $p' = p + zb \bmod \Z^d$:
\begin{itemize}
  \item $\abs{p' - p^{(r)}}_\infty \le \frac{R_q}{2B}\abs{b}_\infty + q e^{-B^{10}} \le \frac{R_q}{2} + q e^{-B^{10}} < R_q$, so $B_\infty(p', 3 R_q)$ (radius $3 R_q \le r_{\max}$) contains $\mathcal{B}_r$;
  \item since $\vol(B_\infty(p', 3 R_q)) = 3^d \vol(\mathcal{B}_r)$ and at least $\frac{1}{10}$ of $\mathcal{B}_r$ disagrees with $f(p')$, the fraction of $B_\infty(p', 3 R_q)$ disagreeing with $f(p')$ is at least $\frac{1}{10 \cdot 3^d} > \frac{1}{20 \cdot 3^d}$.
\end{itemize}
Hence $p' \in E_B$ for every $z \in U_q$, so $U_q \subseteq \{z \in \T : p + zb \in E_B\}$ (Figure~\ref{fig:circle_arcs}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.98, >=Stealth]
  \draw[ink, thick] (0,0) -- (4.1,0);
  \fill[sea] (0,0) circle (2.5pt);
  \fill[warm] (4.1,0) circle (2.5pt);
  \node[sea, below, font=\scriptsize\bfseries, align=center] at (0,-0.16) {$z=0$\\($>90\%$ label $\ell_0$)};
  \node[warm, below, font=\scriptsize\bfseries, align=center] at (4.1,-0.16) {$z=h/\abs{b}_\infty$\\($>90\%$ label $\ell_1$)};

  \fill[sea!35] (1.80,-0.25) rectangle (2.05,0.25);
  \fill[warm!35] (2.05,-0.25) rectangle (2.30,0.25);
  \draw[ink, thick] (1.80,-0.25) rectangle (2.30,0.25);
  \fill[ink] (2.05,0) circle (2pt);
  \node[ink, above, font=\scriptsize\bfseries, align=center] at (2.05,0.32) {balanced ball $\mathcal{B}(z_q)$\\(each label $\le 50\%$)};

  \draw[ink!70, very thick, ->] (4.65,0.12) -- (5.95,0.12) node[midway, above=3pt, font=\scriptsize, align=center] {flow by\\$\sigma r m v$};

  \begin{scope}[shift={(8.25,0.12)}]
    \draw[ink!35, thick] (0,0) circle (1.62cm);
    \foreach \ang in {15, 152.5, 290, 67.5, 205, 342.5, 120, 257.5} {
      \draw[warm, line width=3.2pt] (\ang-6:1.62cm) arc (\ang-6:\ang+6:1.62cm);
    }
    \node[ink, font=\small\bfseries, align=center] at (0,0.32) {Circle $\T$};
    \node[muted, font=\scriptsize, align=center] at (0,-0.26) {$q$ disjoint arcs $I_{q,r}$\\all inside $E_B$};
    \node[warm, right, font=\scriptsize\bfseries, align=left] at (1.92,0.15) {Each arc width: $\dfrac{R_q}{B}$\\[6pt]Total length $\abs{U_q}$:\\[2pt]$q \cdot \dfrac{R_q}{B} = \dfrac{c_2 \eta}{B^{10}}$\\[2pt](independent of $q$)};
  \end{scope}
\end{tikzpicture}
\vspace{-4pt}
\caption{Sliding a ball along the test segment produces a balanced ball $\mathcal{B}(z_q)$. Flowing it at $q$ integer times rotates it around $\T$ by multiples of $\sigma\gamma$, generating $q$ disjoint arcs inside $\{z : p + zb \in E_B\}$ of total length $c_2 \eta B^{-10}$ at every separated scale.}
\label{fig:circle_arcs}
\end{figure}

For distinct $1 \le r_1 < r_2 \le q$, Lemma~\ref{lem:bad-gamma} gives $\norm{(r_2 - r_1)\gamma} \ge \frac{1}{3(q-1)} > \frac{1}{3q}$, whereas each arc $I_{q,r}$ has length $\frac{R_q}{B} = \frac{c_2 \eta}{B^{10} q} \ll \frac{1}{3q}$. Therefore the $q$ arcs $I_{q,1}, \dots, I_{q,q}$ are pairwise disjoint, and their total length is
\[
  \abs{U_q} = q \cdot \frac{R_q}{B} = \frac{c_2 \eta}{B^{10}},
\]
independent of $q$.

\subsection{Fresh length across scales and the final contradiction}

For any separated scale $q$, let $W_{<q}$ be the union of all arcs $U_{q'}$ from earlier separated scales $q' < q$. Because successive retained scales grow by at least $D_1$, the total number of earlier arcs is at most
\[
  \frac{q}{D_1} + \frac{q}{D_1^2} + \frac{q}{D_1^3} + \dots = \frac{q}{D_1 - 1}.
\]
Merging overlapping arcs only reduces the number of components, so $W_{<q}$ is a union of $K \le \frac{q}{D_1 - 1}$ disjoint intervals $J_1, \dots, J_K \subset \T$, with $\abs{W_{<q}} \le L_B(p) = o(1)$.

Put $\delta := \frac{R_q}{2B}$ and $z_{q,r} := z_q + \sigma r \gamma \bmod 1$, so $I_{q,r} = [z_{q,r} - \delta, z_{q,r} + \delta]$. Averaging over the offset $s \in [-\delta, \delta]$ gives
\[
  \frac{\abs{U_q \cap W_{<q}}}{\abs{U_q}}
  = \frac{1}{2\delta} \int_{-\delta}^{\delta} \left(\frac{1}{q} \sum_{r=1}^q \mathbf{1}_{W_{<q}}(z_{q,r} + s)\right) ds.
\]
Fix $s \in [-\delta, \delta]$ and set $\alpha := z_q + s$ and $\zeta_r := \alpha + \sigma r \gamma \bmod 1$ ($1 \le r \le q$). Because $p_q / q$ is a convergent of $\gamma$, Section~\ref{sec:cf} gives $\gcd(p_q, q) = 1$ and $\abs{\gamma - p_q/q} < 1/(q \cdot q_{\mathrm{next}}) < 1/q^2$, so for every $1 \le r \le q$,
\[
  \left|r\gamma - \frac{r p_q}{q}\right| < \frac{r}{q^2} \le \frac{1}{q}.
\]
Since $\gcd(p_q, q) = 1$, the matched points $\hat{\zeta}_r := \alpha + \sigma \frac{r p_q}{q} \bmod 1$ ($r = 1, \dots, q$) form a uniform $q$-grid of spacing $1/q$ on $\T$, and each $\zeta_r$ lies within $1/q$ of $\hat{\zeta}_r$. For any interval $J \subset \T$, $\zeta_r \in J$ implies $\hat{\zeta}_r$ lies in the widened interval of length $\le \abs{J} + 2/q$, which contains at most $q(\abs{J} + 2/q) + 1 = q\abs{J} + 3$ points of a uniform $q$-grid. Summing over $J_1, \dots, J_K$ gives
\[
  \frac{1}{q} \sum_{r=1}^q \mathbf{1}_{W_{<q}}(\zeta_r)
  \le \frac{1}{q} \sum_{k=1}^K (q\abs{J_k} + 3)
  = \abs{W_{<q}} + \frac{3K}{q}
  \le L_B(p) + \frac{3}{D_1 - 1}.
\]
Averaging over $s \in [-\delta, \delta]$ preserves the same bound:
\[
  \frac{\abs{U_q \cap W_{<q}}}{\abs{U_q}} \le L_B(p) + \frac{3}{D_1 - 1}.
\]

With $D_1 = 13$, we have $\frac{3}{D_1 - 1} = \frac{1}{4}$. Since $L_B(p) = o(1)$, for all sufficiently large $B$ we have $L_B(p) < \frac{1}{4}$, so at every separated scale $q$ at most $\frac{1}{2}$ of $U_q$ is covered by $W_{<q}$. Hence at least $\frac{1}{2} c_2 \eta B^{-10}$ of $U_q$ is disjoint from all earlier separated scales. Summing these pairwise disjoint fresh pieces inside $\{z \in \T : p + zb \in E_B\}$ over all $\ge \frac{1}{2} c_4 B^{10}$ separated scales yields
\[
  L_B(p) \ge \left(\frac{1}{2} c_4 B^{10}\right) \cdot \left(\frac{1}{2} c_2 \eta B^{-10}\right) = \frac{1}{4} c_2 c_4 \eta > 0,
\]
a strictly positive constant independent of $B$, contradicting $L_B(p) \to 0$ as $B \to \infty$. Therefore normalized volume $\mu$ is ergodic, and Proposition~\ref{prop:erg-to-ud} completes the proof of Theorem~\ref{thm:main}. \hfill$\square$

\appendix
\section{Dictionary of Main Symbols}\label{app:symbols}

\begin{center}
\small
\begin{tabular}{@{}lp{11.4cm}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$D,\; g_1,\dots,g_d$ & Finite set of unit-cube labels and face-crossing permutations (Section~\ref{sec:setup}). \\
$G,\; w_t(p)$ & Group $G = \langle g_1,\dots,g_d \rangle$ and crossing word up to time $t$ from phase $p$ (Section~\ref{sec:setup}). \\
$\T^d = (\R/\Z)^d,\; \lambda_d$ & $d$-dimensional torus of fractional phases $p \in [0,1)^d$, with Lebesgue volume $\lambda_d$. \\
$\Phi_t,\; \mu$ & Straight-line polycube flow on $\T^d \times D$ and normalized volume $\mu = \lambda_d / \abs{D}$ (Sections~\ref{sec:setup}, \ref{sec:reduction}). \\
$\abs{z}_\infty,\; \norm{s}$ & Maximum coordinate norm $\max_i \abs{z_i}$ on $\R^d$ and nearest-integer distance $\min_{k \in \Z} \abs{s - k}$ on $\R$ (Sections~\ref{sec:cf}, \ref{sec:cuts}). \\
$N_j,\; x$ & $N_1 = 16$, $N_{j+1} = 2^{2^{N_j}}$; $x = [0;a_1,a_2,\dots]$ has $a_{N_j} = 2$ and $1$'s elsewhere. \\
$\gamma,\; \gamma',\; K$ & $\gamma = (\sqrt{5}-1)/2 = [0;\overline{1}]$, conjugate $\gamma' = -1-\gamma$, field $K = \Q(\gamma) = \Q(\sqrt{5})$. \\
$y_j,\; y_j'$ & Truncated approximant matching $x$ through $a_{N_j}=2$ then all $1$'s, and its conjugate (Section~\ref{sec:cf}). \\
$v,\; m,\; u = a + \gamma b$ & Normalized positive velocity $v$ ($v_1 = 1$), common denominator $m$, and approximating velocity $u$ with $a, b \in \Z^d$, $a_1=m$, $b_1=0$, $\max(\abs{a}_\infty,\abs{b}_\infty) \le B$, $\abs{mv-u}_\infty \le e^{-B^{10}}$. \\
$f : \T^d \to D,\; \mathcal{G}$ & Hypothetical invariant single-label map and non-commutation graph of $g_1,\dots,g_d$ (Section~\ref{sec:reduction}). \\
$w_B,\; w,\; h,\; \kappa,\; \rho,\; P_B$ & Normalized $b/\abs{b}_\infty \to w$, step size $h \in (0,1/4)$, interior margin $\kappa$, disagreement volume $\rho$, and disagreement set $P_B$ with $\lambda_d(P_B) \ge \rho$ (Section~\ref{sec:disagreement}). \\
$q,\; \Delta,\; R_q$ & Fibonacci convergent denominator $q \in [B^2, \exp(B^{10}/4)]$, cut spacing $\Delta = \eta/(B^8 q)$, ball radius $R_q = c_2 \Delta / B$ (Sections~\ref{sec:cuts}--\ref{sec:counting}). \\
$E_B,\; L_B(p)$ & Non-Lebesgue-density phases ($\lambda_d(E_B) \to 0$) and their $1$-dimensional measure on the circle $p + zb$ (Section~\ref{sec:counting}). \\
\bottomrule
\end{tabular}
\end{center}

\section*{Acknowledgments}
The author warmly thanks Jozsef Beck for posing the polycube uniform distribution question that inspired this work.

This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}